%% file: main.tex
\documentclass[10pt]{article}
\input{packages}
\input{commands}

\title{Partitioning Complex Objects\\into Printable Pieces in 2D and 3D}
\author{Reilly Browne}
\date{December 2026}

\begin{document}
\nolinenumbers % Remove this line to restore the template's review numbers.
\maketitle
\input{sections/intro}

\input{sections/overview}
\input{sections/maps}
\input{sections/logarithmic}
\input{sections/tradeoff}

\input{sections/fast}
\input{sections/connected}
\input{sections/disco}
\input{sections/schemes}
\input{sections/conclusion}

\clearpage
\begingroup\raggedright
\IfFileExists{plainurl.bst}{\bibliographystyle{plainurl}}{\bibliographystyle{plain}}
\bibliography{bib}
\endgroup
\end{document}

%% file: packages.tex
\usepackage{hchang}
\usepackage{cleveref}
\usepackage{comment}
\usepackage{tabularx}
\IfFileExists{thmtools.sty}{\usepackage{thmtools}}{}
\IfFileExists{thm-restate.sty}{\usepackage{thm-restate}}{}
\IfFileExists{titling.sty}{\usepackage{titling}}{}

\usepackage{graphicx} % Required for inserting images

\usepackage{amsmath}
\usepackage{setspace}
\usepackage{enumerate}
\usepackage[parfill]{parskip}
\usepackage{comment}
\usepackage{lineno}
\usepackage{xspace}
\usepackage[most]{tcolorbox}
\usepackage[letterpaper,textwidth=6.28in,textheight=9.05in,centering]{geometry}
\usepackage{tikz,booktabs,array}
\usetikzlibrary{arrows.meta,calc,positioning,fit,backgrounds}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{array}

%% file: commands.tex
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Def}[2]{\hypertarget{def:#1}{{\normalfont\EMPH{#2}}}}
\DeclareRobustCommand{\Use}[2]{{\hypersetup{linkcolor=ink}\hyperlink{def:#1}{{\upshape\emph{#2}}}}}
\newcommand{\SC}{\Use{sc}{Small Cover}\xspace}
\newcommand{\DS}{\Use{ds}{Disco-Small Cover}\xspace}
\newcommand{\cpiece}{\Use{cp}{complete piece}\xspace}
\newcommand{\cpieces}{\Use{cp}{complete pieces}\xspace}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\cl}{\operatorname{cl}}

\newcommand{\eps}{\varepsilon}
\newcommand{\Wone}{\ensuremath{\mathrm{W}[1]}\xspace}
\newcommand{\secref}[1]{\hyperref[sec:#1]{Section~\ref*{sec:#1}}}
\newcommand{\lem}[1]{\hyperref[l:#1]{Lemma~\ref*{l:#1}}}
\newcommand{\thm}[1]{\hyperref[t:#1]{Theorem~\ref*{t:#1}}}
\newcommand{\figref}[1]{\hyperref[f:#1]{Figure~\ref*{f:#1}}}
\newcommand{\backmap}[1]{\noindent{\footnotesize\sffamily\hyperlink{map:#1}{Return to proof map}}\par\nobreak}
\newcommand{\topic}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\definecolor{ink}{HTML}{18334A}
\definecolor{lake}{HTML}{166E72}
\definecolor{sand}{HTML}{CC7329}
\definecolor{ice}{HTML}{E5F0F5}
\definecolor{mist}{HTML}{E3F2ED}
\definecolor{ruby}{HTML}{A1393F}
\definecolor{slate}{HTML}{506575}
\hypersetup{linkcolor=lake,citecolor=lake,urlcolor=lake,
 pdftitle={Partitioning Complex Objects into Printable Pieces in 2D and 3D},
 pdfauthor={Reilly Browne},bookmarksnumbered=true}
\newcommand{\maptitle}[2]{\clearpage\hypertarget{map:#1}{}%
  \subsection{#2}\noindent{\sffamily\small\color{slate}
  \secref{#1}\enspace$\cdot$\enspace\thm{#1}}\par}
\newenvironment{proofmap}{\par\smallskip\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
  mapstep/.style={draw=lake!50,fill=mist,rounded corners=2pt,
    inner sep=3.5pt,minimum height=.8cm,font=\sffamily\footnotesize,align=center},
  goal/.style={mapstep,draw=ink!65,fill=ice},
  dep/.style={-{Stealth[length=1.65mm,width=1.45mm]},semithick,slate}]
}{\end{tikzpicture}\end{center}}
\newcommand{\Lnode}[4]{\node[mapstep] (#1) at (#2,#3)
  {\hyperref[l:#1]{\textbf{L\ref*{l:#1}}\enspace #4}};}
\newcommand{\Tnode}[4]{\node[goal] (#1) at (#2,#3)
  {\hyperref[t:#1]{\color{ink}\textbf{T\ref*{t:#1}}\enspace #4}};}
\newcommand{\edgeof}[2]{\draw[dep] (#1)--(#2);}
\newenvironment{plate}{\par\begingroup\centering\smallskip\noindent
\begin{minipage}{\linewidth}\centering\phantomsection}{\end{minipage}\par\endgroup}
\newcommand{\fcap}[2]{\par\smallskip\stepcounter{figure}\figlabel{#1}%
  {\raggedright\sffamily\footnotesize\textbf{Figure~\thefigure.}\enspace #2\par}}
\tikzset{lbl/.style={font=\sffamily\footnotesize,text=ink,align=center},
  markpt/.style={circle,inner sep=1.5pt,fill=ink},
  wire/.style={line width=1.1pt,draw=lake,line cap=round,line join=round},
  arr/.style={-{Stealth[length=2mm]},semithick,ink},
  wall/.style={draw=ink,line width=.75pt,line join=round}}
\setlist{topsep=3pt,itemsep=2pt,leftmargin=*}
\pretocmd{\lemma}{\Needspace{4\baselineskip}}{}{}
\pretocmd{\theorem}{\Needspace{5\baselineskip}}{}{}

\newcommand{\statement}[1]{\phantomsection\label{#1}}
\makeatletter
\newcommand{\figlabel}[1]{\protected@edef\@currentlabel{\thefigure}\label{f:#1}}
\makeatother

%% file: sections/intro.tex
\begin{abstract}
We study 2 partitioning problems for polygonal/polyhedral domains in 2D and 3D that relate to the complexity of 3D printing an object in parts for efficient assembly. The first version \emph{small cover} demands that every piece in the partition of $P$ is a connected subset of $P$ which fits inside of a unit square/cube. For this version of the problem, we find a randomized $O(\log n)$-approximation in 3D, matching the $\Omega(\log n)$-hardness result presented in Aamand, Abrahamsen, Browne, Goswami, Kasthurirangan, Kleist, Mitchell, Polishchuk, and Stade [SOCG '26] (unless P=NP). For 2D, we show that the problem is $W[1]$-hard, ruling out the existence of an EPTAS (unless FPT=$W[1]$), meaning the PTAS of Aamand, Abrahamsen, Browne, Goswami, Kasthurirangan, Kleist, Mitchell, Polishchuk, and Stade [SOCG '26] is optimal up to the dependence on $\epsilon$ in the exponent. If we allow for bicrtieria approximation in the 3D case, where the resource augmentation is in allowing the pieces to instead fit in squares/cubes of side length $1+\epsilon$, we show the existence of an $O(1/\epsilon^3)$ approximation, and matching hardness of approximation up to constant factors. In the 2D case, we show a bicriteria EPTAS. If the connectedness restriction is dropped, then we refer to this as \emph{disco-small cover}, and provide matching hardness and approximation results in 2D.
\end{abstract}

\section{Introduction note}

A key problem within 3D-printing is finding the minimum number of necessary \emph{print jobs} in order to realize a particular product. This is of particular concern for objects which are much larger than the print bed, where a lack of care in planning can lead to a print schedule that is itself long and produces pieces which take a long time to assemble. There have been several proposed heuristics for this general problem  \cite{Luo2012Chopper, Chen2022Skeleton, Jiang2017Models, Ko2025DECOmposer, Yao2024Comparative, Vanek2014Packmerger}. For algorithms with theoretical guarantees, the current work has largely focused on positive results for 2 dimensions \cite{aamand,Abrahamsen2025Partitioning}, leaving open questions regarding the 3D case. We give resolution for a compelling version of this partitioning problem for which the only known prior result was hardness of approximation within $c \log n$ for a constant $c$ \cite{aamand}.

This specific version of partitioning for 3D printing that we consider is \emph{small partition}. Small partition was first introduced by Abrahamsen and Rasmussen\cite{Abrahamsen2025Partitioning} for the 2D case, and requires that each piece in the partition fits inside of an axis-aligned square, representing the print bed. In 3D, this naturally applies to a piece fitting in an axis-aligned cube. In addition to this restriction on the pieces, we can consider whether the "printed pieces" must be connected regions or not. If they are connected, then we refer to this as a \emph{small cover}, and if the connectedness restriction is dropped then it is \emph{disco-small cover}. Both notions are natural in their own right, with the former modeling situations where assembly is particularly expensive and the latter modeling situations where printing is the bottleneck.

For both of these versions, we develop several approximation algorithms as well as matching proofs of algorithmic hardness. For the 2D version, we show that the PTAS of Aamand, Abrahamsen, Browne, Goswami, Kasthurirangan, Kleist, Mitchell, Polishchuk, and Stade \cite{aamand} is largely the best we can hope for unless FPT=$W[1]$. If we allow for \emph{bicriteria} approximation, we can bypass the $W[1]$-hardness to obtain a bicriteria EPTAS. For the 3D version of \emph{small cover}, we show a \emph{randomized} $O(\log n)$ approximation which matches the known hardness of approximation. In the bicriteria regime, we show a $((\frac{1}{\eps}+1)^3,1+\eps)$-approximation and give nearly matching hardness of approximation.

Importantly, Aamand, Abrahamsen, Browne, Goswami, Kasthurirangan, Kleist, Mitchell, Polishchuk, and Stade \cite{aamand} showed that in all dimensions 2 or greater, this problem reduces (in polynomial time) to the equivalent coverage problem where the interior-disjointedness condition on the pieces is relaxed. With this in mind, we will phrase all results in terms of the \emph{covering} problem, since this is the version of the problem that is easiest to analyze. We are primarily concerned with ensuring polynomial-time runtime, so it is possible that doing the partition directly could be necessary for runtime optimization. With this in mind, we give a summary of the state of \emph{small cover} and \emph{disco-small cover} in Table~\ref{tab:results}.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{|l|c|c|c|c|}
\hline
& Hardness & Approximation
& Bicriteria Hardness & Bicriteria Approximation \\ \hline

2D Small Cover
& $W[1]$
& PTAS \cite{aamand}
& None
& $(1+\eta,1+\delta)$ EPTAS \\ \hline

2D Disco-Small Cover
& $W[1]$
& PTAS \cite{aamand}\textsuperscript{*}
& None
& $(1+\eta,1+\delta)$ EPTAS \\ \hline

3D Small Cover
& $\Omega(\log n)$
& $O(\log n)$
& $(\varepsilon^{-3},1+\varepsilon)$
& $((\varepsilon^{-1}+1)^3,1+\varepsilon)$ \\ \hline

3D Disco-Small Cover
& $W[1]$
& PTAS \cite{aamand}\textsuperscript{*}
& None
& $(1+\eta,1+\delta)$ EPTAS\textsuperscript{*} \\ \hline
\end{tabular}

\caption{Results on different versions of \emph{small cover}.
Here hardness refers to the hardness of approximation under
$\mathrm{P}\neq\mathrm{NP}$ unless stated otherwise.
Results marked with an asterisk follow directly from techniques
presented here or in the accompanying citation, but are
excluded for brevity.}
\label{tab:results}
\end{table}

\subsection{Purpose and Methodology}

The remaining sections were developed and written through a series of prompts to ChatGPT Astra 6-6.3. The results have been verified formally in Lean (up to references to refereed publications, which have not been formalized here) and checked over manually.  However, the writing has been minimally changed from the final output from Astra with the requested formatting. The purpose of this writeup is to provide the community with these results in a form which can be used for further development, but has not been optimized for human understanding. Our plan is to provide a more polished version in the near future with improved exposition of the proofs. 

In the interest of transparency and for those interested in the development process of these results, we also give the prompts used to generate the results. Due to privacy restrictions, the full conversation links are not available, but the human-side responses for each section are given. The prompts related to Lean formalization are omitted, since these were largely a series of requests to continue working and to abandon verifying entire bodies of prior work.

\paragraph{Conversation 1: an $O(\log n)$ approximation for 3D Small Cover}
On November 15th, 2026, we started a new conversation with ChatGPT Astra 6. This was also the first conversation in a new project folder. The prompt read:

\PROMPT{``Consider the paper: https://arxiv.org/pdf/2603.23216, we want to get a O(log n) approximation for small cover in simple polyhedra. This is asymptotically optimal from the provided hardness. Simple discretizations are known to not work, and the standard greedy set cover doesn't work since the universe size is infinite. I have also tried to use non-oblivious local search.''}

This link was referencing the arXiv version of Aamand, Abrahamsen, Browne, Goswami, Kasthurirangan, Kleist, Mitchell, Polishchuk, and Stade \cite{aamand}. The primary difference between the Astra 6 output and the final output is the localization of demands. In the original version, the fact that a given pieces can touch at worst 27 integer grid cells was used to show a 27 factor in its equivalent of Lemma~\ref{l:local}. Astra 6.3 optimized this to the more reasonable 8-factor due to rudimentary coloring of the integer grid cells.

Upon the positive response, we asked ChatGPT to write up the result in our preferred LaTeX formatting. The remainder of that conversation was then dedicated to formalizing the result in Lean and attempts to simplify the argument.

\textbf{Conversation 2: a bicriteria algorithm for 3D Small Cover}
On November 29th, 2026, we started another conversation within the same project folder, this time with ChatGPT Astra 6.2. The initial prompt was the following:

\PROMPT{``Feel free to use the other chat in this project, https://arxiv.org/pdf/2603.23216, and the following ideas to get a bicriteria PTAS for the problem of finding a minimum small cover in 3D. Note that the dual problem has a 2-approx from general metric k-center approximations, so our allowed budget for bicriteria is (1+eps), constant augmentation of the bounding squares is unacceptable. Some ideas to try include the obvious starting point of discretization, attempting to find a family of augmented pieces that permit a support graph with polynomial expansion (https://arxiv.org/abs/2604.00219 for definition of support graph), and localization (as done in the other chat).''}

Here we again accessed \cite{aamand} and gave a reference to another paper by Browne and Chang \cite{browne2026dominating} which details the notion of a support graph. Support graphs are useful in proving that local search provides a PTAS for a given problem, but the issue soon became apparent that even if we use the resource augmentation to restrict our consideration to a discrete candidate set, the hardness of approximation rules out a bicriteria PTAS. We let ChatGPT think for 12 minutes before interjecting with another suggestion:

\PROMPT{``note that the localization would cost us a factor in the primal approximation, which would be acceptable''}

The hope here was to start with the local version to show a PTAS there, but even this was ultimately in vain since the constant of approximation must depend on the resource augmentation due to the hardness result. After this second prompt, ChatGPT returned both the hardness of approximation as well as the approximation algorithm. The reformatting and clarification questions made up the rest of the conversation.

The Lean formalization of this result was done later in a devoted formalization chat with the remaining results.

\textbf{Conversation 3: 2D hardness and bicriteria results}
On December 1st, 2026, we started another chat in the same project using ChatGPT Astra 6.2. For the initial prompt, we uploaded a PDF of Daniel Marx's ``Efficient approximation schemes for geometric problems?'' \cite{marx} and gave the following directions:

\PROMPT{``I would like to show W[1]-hardness for the 2D small cover problem in https://arxiv.org/pdf/2603.23216. Since partition and cover are the same under polynomial factors, feel free to reduce to either.  I have uploaded Daniel Marx's paper on W[1]-hardness for covering a set of points with a discrete set of squares as inspiration, since I believe that a similar construction should work for the small cover polygon problem.''}

With this prompt, it was able to adapt Marx's argument for covering discrete point sets with squares into an equivalent construction for \emph{small cover}. The construction didn't seem to require the fact that a useful square could have 2 or more components of interest, so it seemed natural to ask whether the proof was contingent on the connectedness condition. As such, we gave the following prompt on December 2nd, 2026: 

\PROMPT{``does this construction also work for the case where the connectedness condition is dropped? as in \newline https://rajalo.github.io/papers/Fast\_Covers\_with\_Small\_Pieces\%20(1).pdf, disco-small cover''}

This was referencing Abrahamsen, Browne, Goswami, Kasthurirangan, Mitchell, Perk, and Polishchuk, \cite{abrahamsen2026practical} which was presented at YRF2026, where the \emph{disco small cover} terminology was introduced. ChatGPT reported that this construction did indeed apply to that version of the problem. To push it one step further in the disconnected case, we prompted:

\PROMPT{``Try to make the construction work for simple polygons''}

Which returned the initial version of the opened construction used in the final version. At this point, the hardness left the obvious question of whether it can be subverted with a bicriteria EPTAS. The intuition here was that resource augmentation allowed us to reduce to a low-ply set system which inherits the non-piercing property from \cite{aamand}, but the exact path forward was not entirely obvious, so the use of low-treewidth embeddings (intending Filtser and Le \cite{filtser2022low} in particular) was suggested as a possible guess to close the loop. Evidently, a much simpler (and more viable) path using the sparsity of the set system was discovered with the following prompt:

\PROMPT{``Try to show Bicriteria EPTAS for both Small Cover and Disco Small Cover in polygons with holes. Here the resource augmentation is in the side lengths of the squares. In both cases, snapping to the grid gives us bounded ply non-piercing regions, which is enough for Local Search PTAS, but try to argue, maybe using Hung Le’s work on low-treewidth embeddings, and the equivalence of polygonal domains and planar metrics to show that this bounded ply case yields a bicriteria EPTAS.''}

We did not request that it was formatted in our preferred manner at the end of this chat, and instead delayed this until the final compilation of results.

\textbf{Conversation 4: Formatting and compilation}
On December 26th, 2026, we started a 4th chat in the same project, this time with ChatGPT Astra 6.3. This chat was the one which produced the results sections below. We only used 1 prompt in this chat, with specifications that were hopefully helpful in making the compiled paper more easy to navigate for readers. We provided the desired formatting template and the following prompt:

\PROMPT{``Read the other chats from this project. I would like to write a paper on the following results from the other chats:}

\PROMPT{1) O(log n) approximation algorithm for 3D Small Cover
2) The tradeoff hardness of bicriteria approximation for 3D Small Cover
3) The simple bicriteria approximation algorithm for 3D Small Cover, with the runtime optimized to be subcubic in n, and FPT in epsilon.
4) The W[1]-hardness for 2D Small Cover
5) The W[1]-hardness for 2D Disco-Small Cover
6) The bicriteria EPTASes for 2D Disco-Small Cover}

\PROMPT{For the writing, use the Development Template attached here. In general, newly define terms use \textbackslash EMPH{} when stated in their definition, repeated new terms from this paper should then use \textbackslash emph{} outside of the definition. Link back these later \textbackslash emph{} instances to the original definition of the term.  Always define terms before you use them. For each numbered result, devote a section of the paper to it. Include an overview section in the beginning with the following information:}

\PROMPT{1. Definitions of all problems
2. For each section, provide a map of the lemma structure for the main theorem with clickable links to the relevant lemmas.
3. For algorithms results, provide a human-language description (minimal math mode) of the algorithm and an figure with a small example with \~30 vertices and using at most 8 pieces.
4. For hardness results, provide a figure of each gadget as well as a human-language description (minimal math mode) of the construction.}

\PROMPT{Provide a downloadable zip in the same format as the development template, with the name "Partitioning Complex Objects into Printable Pieces in 2D and 3D". Also use this as the paper title.''}

The result was a navigable manuscript with some of the arguments simplified seemingly due to the improvement in the model and some cross-pollination of the proofs. For example, Lemma~\ref{l:event} is shared between Sections~\ref{sec:log} and \ref{sec:scheme}. In the interest of the experiment, the primary tweaks have been some minor terminological changes and section titles. Otherwise, the writing is largely structured as was originally produced.

The Lean formalization was carried out primarily in a fifth chat. All theorems are verified, up to dependencies on prior work. The files are hosted on my Github \href{https://github.com/Rajalo/Small-Cover-Lean/tree/main/December2026}{Small Cover in Lean 4 (December 2026)}.

%% file: sections/overview.tex
\section{Technical Overview}\label{sec:overview}
\subsection{Problems and conventions}
Let $P\subset\R^d$, $d\in\{2,3\}$, be a compact polygonal domain or polyhedral solid with connected interior. We take $P$ to be \Def{rc}{regular closed}, meaning $P=\cl(P^\circ)$, and assume its boundary is an embedded polyhedral manifold. Holes are allowed. A \Def{simple}{simple polygon} has one boundary cycle. The input has rational coordinates. We write $n$ for its combinatorial complexity, counting the triangles of a triangulated boundary in three dimensions, and $L$ for its binary encoding length.

A \Def{box}{print box} of side $s>0$ is a translate of $[0,s]^d$. A \Def{piece}{piece} is the closure of a nonempty connected open polyhedral subset of $P$. It is \Def{small}{small} at scale $s$ if it lies in one \Use{box}{print box} of that side. A \Def{cover}{cover} is a finite family of such sets with union $P$. A \Def{partition}{partition} also requires pairwise disjoint interiors.

In \Def{sc}{Small Cover} we minimize the number of \Use{small}{small} \Use{piece}{pieces}, with $s=1$ unless specified. In \Def{ds}{Disco-Small Cover} a single job can contain several disconnected parts fitting together in one \Use{box}{print box}. Its region may be any finite union of \Use{piece}{pieces} in that box. Write $\OPT_s(P)$ and $\OPT_s^{\rm D}(P)$ for the respective minima. Their decision versions ask whether the minimum is at most a given integer $K$. Requiring a \Use{partition}{partition} gives \Def{sp}{Small Partition} and \Def{dp}{Disco-Small Partition}.

For a closed box $B$, a \Def{cp}{complete piece} is the closure of one component of $P^\circ\cap B^\circ$. Every admissible connected job in $B$ lies in one such closure. One can equivalently use $P^\circ\cap B$ before taking components, as in Aamand et al.~\cite{aamand}. Indeed, a sufficiently small ball around each included boundary point of $B$ lies in $P^\circ$ and meets $B^\circ$ in a nonempty convex set. Adding these points attaches each to just one open component, locally constantly. Contact through $\partial P$ alone cannot join jobs.

\clearpage
\subsection{Guarantees and scope}
For disconnected jobs we may use $\cl(P^\circ\cap B^\circ)$, discarding the empty set. Thus covering by closed boxes gives exactly the same optimum. In fact, the points of $P^\circ$ off all box boundaries are dense in $P$ and are covered by open boxes. Assigning full-dimensional overlay cells to single boxes and taking closures also gives the same number or fewer jobs in a \Use{dp}{disco-small partition}~\cite{practical}. In the connected planar case equality of the two optima follows from Aamand et al.~\cite[Theorem~10]{aamand}. Our three-dimensional upper bounds produce \Use{cover}{covers}. We make no claim that their overlaps can be removed while preserving connectivity.

An \Def{bi}{$(\alpha,\beta)$ bicriteria guarantee} permits at most $\alpha$ times the unit-side optimum for the same problem and side at most $\beta$. A \Def{fpt}{fixed-parameter algorithm} with parameter $p$ takes time $f(p)L^c$ with computable $f$ and absolute $c$, abbreviated FPT. An \Def{eptas}{efficient polynomial-time approximation scheme} (EPTAS) has count factor $1+\eta$ and is \Use{fpt}{FPT} in $1/\eta$. In the \Use{bi}{bicriteria} version the side is at most $1+\delta$ and $1/\delta$ is also a parameter. We specify the output convention separately. We use \Def{wh}{\Wone-hardness} in the usual sense of parameterized reductions, here by reducing the problem of finding $k$ pairwise adjacent vertices in a graph, called \Def{clique}{Clique}.

For an algorithm that lists jobs, the \Def{delay}{delay} is the maximum time between outputs, including the time to the first output after preprocessing and from the last to termination.

\begin{center}\small
\begin{tabular}{@{}l >{\raggedright\arraybackslash}p{.285\linewidth} >{\raggedright\arraybackslash}p{.55\linewidth}@{}}
\toprule
 & Problem & Result and scope\\
\midrule
\hyperref[sec:log]{\S 2} & 3D \SC & $O(\log(2+n))$ at unit side, expected output-polynomial bit complexity\\[3pt]
\hyperref[sec:gap]{\S 3} & 3D \SC & $\Omega(\eps^{-3})$ hardness at side $1+\eps$, on bounded solids with handles allowed\\[3pt]
\hyperref[sec:fast]{\S 4} & 3D \SC & $(\lceil1/\eps\rceil+1)^3$ at side $1+\eps$, nearly linear \Use{delay}{delay} per job for fixed $\eps$\\[3pt]
\hyperref[sec:conn]{\S 5} & Planar \SC & \Use{wh}{\Wone-hard} in $K$ on orthogonal domains with holes allowed\\[3pt]
\hyperref[sec:disco]{\S 6} & Planar \DS & \Use{wh}{\Wone-hard} in $K$ even on \Use{simple}{simple orthogonal polygons}\\[3pt]
\hyperref[sec:scheme]{\S 7} & Both planar problems & Deterministic $(1+\eta,1+\delta)$ \Use{eptas}{EPTASes}, with succinct output for large coordinates\\
\bottomrule
\end{tabular}
\end{center}

The exact-side algorithm addresses the logarithmic hardness phenomenon in~\cite{aamand}, whose lower bound uses binary description length. We separate $L$ from $n$ throughout. Even a box with eight vertices can have exponential length in $L$, hence require exponentially many jobs. The running times in three dimensions allow for listing them.

\topic{Relation to previous work}Aamand et al.~\cite{aamand} obtained a planar approximation scheme by searching for exchanges among connected jobs. Their three-dimensional hardness result holds even for solids homeomorphic to a ball. Abrahamsen et al.~\cite{practical} studied faster constant approximations, including the model in which separated parts may share a box. Here we ask how the two approximation factors interact and how the running time depends on accuracy. Our planar reductions use the point gadgets of Marx~\cite{marx}, adding material that preserves the choices available to the squares.

\topic{Reading the proof maps}Each result has its own map below. An arrow points from an ingredient to a statement that uses it. Click a numbered node to jump to its lemma (L) or theorem (T). Italic terms link back to their definitions.

%% file: sections/maps.tex
\maptitle{log}{Single criterion approximation for 3D}
\topic{Algorithm}Divide the work among unit cubes of the integer grid. In each cube, ask which jobs cover the material inside it. A job can reach outside that cube to stay connected. If the material inside the open cube has connected interior, use its closure as one job. Otherwise try successively larger estimates of the number needed.

At each estimate, give every candidate equal initial weight. Draw a short list with probabilities proportional to the current weights. To test it, cut space along the input faces and the faces of the proposed boxes. Each resulting open region is either covered throughout or missed throughout. A missed region supplies a point. If the candidates reaching that point have little total weight, double their weights. If many reach it, draw again. Accept only a list that passes the geometric test.

\begin{plate}
\input{figs/unit}
\fcap{unit}{A 32-vertex solid split into three jobs, pulled apart for clarity. Each front notch is $0.36$ wide and $0.26$ deep. The uncut block is $3$ by $0.8$ by $0.42$.}
\end{plate}

\topic{Example}Start the block at the origin. Each integer grid interval along its length contains one centered notch. Extruding the sixteen corners of the footprint gives thirty-two vertices. Each of the three grid cubes meeting the interior contains a connected portion, so the first test succeeds in every cube. Three jobs are necessary already on the back edge.

\topic{Why the list stays short}There can be exponentially many rational placements to draw from. A short list of them divides space into only polynomially many regions. These two counts enter different parts of the proof. The former pays for weight updates and the latter controls how many jobs are returned.

\begin{proofmap}
\Lnode{local}{0}{2.9}{Local budgets}
\Lnode{event}{4.35}{2.9}{Moving planes}
\Lnode{code}{2.15}{1.45}{Rational placements}
\Lnode{count}{6.9}{1.45}{Exact sampling}
\Lnode{net}{11.1}{1.45}{Short nets}
\Lnode{update}{8.8}{0}{Weight updates}
\Tnode{log}{2.15}{0}{Logarithmic bound}
\edgeof{local}{code}\edgeof{event}{code}\edgeof{event}{count}
\edgeof{code}{count}\edgeof{count}{update}\edgeof{net}{update}
\edgeof{update}{log}\edgeof{code}{log}
\draw[dep](local.west)--++(-.33,0)|-(log.west);
\end{proofmap}

\maptitle{gap}{Hardness of 3D Bicriteria}
\topic{Construction}Start with a collection of sets of vertices, each containing one vertex from every class. The task is to select as few vertices as possible while meeting every set. Mark a point called a \Def{tip}{tip} for each set and a \Def{hub}{vertex hub} for each vertex. A narrow tube called a \Def{stem}{stem} leads from each \Use{tip}{tip} to a junction. A separate \Def{path}{incidence path} joins the junction to the hub of each vertex in that set.

Each \Use{path}{path} has three \Def{stage}{stages}, one excursion along each coordinate axis. The two extremes it reaches in each direction identify its class. One box can contain every path to the same hub. Two different classes force a span too large even for the enlarged box.

\begin{plate}
\input{figs/hubs}
\fcap{hubs}{The four parts of the construction. A uses $\eps=1/16$ and marks $0$ and $1/4$ with dashed lines. B shows three paths, each with three \Use{stage}{stages}. C plots coordinate against progress along one \Use{stage}{stage}. D joins the high turns to a distant hub. B--D are schematic.}
\end{plate}

\topic{Paying for unused paths}Group \Use{stage}{stages} with the same class and direction. Join their high turns to a distant point called a \Def{remote}{remote hub}. Each joining segment is a \Def{spoke}{spoke}. One extra job covers this entire group. A job touching a \Use{tip}{tip} cannot reach a \Use{remote}{remote hub}, so these extra connections do not let it change class. Repeating the instance while sharing \Use{remote}{remote hubs} makes the cost of these extra jobs negligible.

\begin{proofmap}
\Lnode{tube}{0}{1.55}{Thickening}
\Lnode{trace}{4.5}{1.55}{Recover a path}
\Lnode{star}{9.55}{1.55}{Common vertex}
\Lnode{aux}{7.1}{0}{Transfer the optimum}
\Tnode{gap}{1.6}{0}{Hardness tradeoff}
\edgeof{tube}{trace}\edgeof{trace}{star}\edgeof{star}{aux}\edgeof{tube}{aux}\edgeof{aux}{gap}
\end{proofmap}

\maptitle{fast}{A near-optimal bicriteria algorithm in 3D}
\topic{Algorithm}Choose a grid spacing no larger than the allowed extra side length. Move a unit cube's lower corner down to this grid and give the cube one extra grid step in every direction of increasing coordinate. Every original job fits in one of these enlarged cubes.

Clip the object inside each small grid cube. Record which connected parts touch through an open patch of a shared face. For each enlarged cube, follow these connections using only the small cubes inside it. This lists its possible jobs. Take any uncovered part and select every listed job reaching it. Mark what they cover and repeat.

\begin{plate}
\input{figs/boxes}
\fcap{boxes}{Four possible horizontal footprints through the red point. Each comes with two height choices, giving eight connected jobs. Pale blue shows material omitted by the corresponding horizontal cut.}
\end{plate}

\topic{Example}Use spacing one and enlarged side two. Start with the box $[0.1,1.9]\times[0.1,1.7]\times[0.1,1.5]$. Cut three rectangular notches from the back down to $y=1.31$ through its full height, as shown. This gives 32 vertices. The red point is at $(0.46,0.48,0.48)$. Each coordinate interval for a candidate through that point is either $[-1,1]$ or $[0,2]$. The two height choices retain material up to height one or the full height. All eight intersections are connected. One includes the entire object, so the algorithm finishes after this batch. Redundant jobs can be discarded.

\topic{Accounting}Every batch includes a new member of a rounded optimum. The number of jobs in one batch depends only on the spacing. Group adjacent grid cubes into cubes of side one called \Def{batch}{unit blocks}. Give them eight colors by alternating along each axis. Processing one color at a time lets us recover nearby jobs without scanning the whole object.

\begin{proofmap}
\Lnode{round}{0}{1.6}{Rounding}
\Lnode{charge}{0}{0}{One charge}
\Lnode{shift}{4.4}{1.6}{Grid shift}
\Lnode{clip}{8.7}{1.6}{Clip the mesh}
\Lnode{glue}{8.7}{0}{Join components}
\Lnode{delay}{8.7}{-1.5}{Local queries}
\Tnode{fast}{4.4}{-1.5}{Fast cover}
\edgeof{round}{charge}\edgeof{shift}{clip}\edgeof{shift}{glue}
\edgeof{clip}{glue}\edgeof{glue}{delay}\edgeof{delay}{fast}
\draw[dep](charge.south)|-(fast.west);
\draw[dep](charge.east)--(4.4,0)--(delay.north west);
\end{proofmap}

\maptitle{conn}{Parameterized hardness for small cover}
\begingroup\small\setlength{\parskip}{2pt}
\topic{Construction}Select one graph vertex on each row and column. The displacement of a square from its nominal position carries the vertex number. A closed route forces the number to stay constant. At a crossing, compare the two numbers. Require equality on the diagonal and adjacency everywhere else.

\begin{plate}
\resizebox{.88\linewidth}{!}{\input{figs/blocks}}
\fcap{blocks}{Five points anchor each square. The three chains transmit, turn and shift a displacement. The red row reads the value.}
\end{plate}

\begin{plate}
\resizebox{.88\linewidth}{!}{\input{figs/wires}}
\fcap{wires}{Four routes lead to $a,b,c,d$. Their strips miss one cell interior. Filling forbidden cells forces a permitted pair. Red dashes mark the two inputs. Layout adapted from Marx~\cite{marx}.}
\end{plate}

\begin{plate}
\resizebox{.68\linewidth}{!}{\input{figs/bands}}
\fcap{bands}{Each closed route repeats one choice. Expansion turns point contacts into positive-area joints. Rescale to unit side.}
\end{plate}

\begin{proofmap}
\Lnode{control}{0}{1.35}{Anchors}
\Lnode{wire}{3.55}{1.35}{Routes}
\Lnode{read}{7.15}{1.35}{Readout}
\Lnode{test}{10.7}{1.35}{Pair test}
\Lnode{complex}{9.6}{0}{Connected material}
\Lnode{trim}{4.35}{0}{Thicken and trim}
\Tnode{conn}{-.1}{0}{Hardness}
\edgeof{control}{wire}\edgeof{wire}{read}\edgeof{read}{test}
\edgeof{test}{complex}\edgeof{read}{complex}\edgeof{complex}{trim}\edgeof{trim}{conn}
\end{proofmap}

\endgroup
\maptitle{disco}{Parameterized hardness of Disco-Small Cover in simple polygons}
\topic{Construction}Begin with the polygon just constructed. Draw a thin vertical cut upward from the top of each hole to the next boundary. Some cuts end on higher holes. Following them always leads to the exterior. This gives a \Use{simple}{simple polygon}. Keep each cut close to the left side of its grid column, leaving room on the right for a vertical line that still sees the entire original cross-section.

\begin{plate}
\input{figs/cuts}
\fcap{cuts}{A system of three cuts. Two holes open directly to the exterior and one opens into its neighbor. The dashed lines avoid all the cuts, whose widths are exaggerated for readability.}
\end{plate}

\topic{Recovering the lost material}Slide each covering square horizontally to the grid so it covers the full width of every column whose sample line it met. The height stays unchanged. Every point deleted by a cut has a surviving sample at the same height in its column. This puts the deleted material back into the cover without increasing the job count.

\begin{plate}
\input{figs/frame}
\fcap{frame}{The same operation can raise the number of connected jobs. The orange part can share the left square with the teal part when disconnected jobs are allowed.}
\end{plate}

\topic{Why the reduction transfers}When there is no clique of the requested size, the preceding construction rules out the specified number of squares even if each square can serve disconnected material. The cuts preserve precisely this property.

\begin{proofmap}
\Lnode{cut}{0}{1.5}{Open the holes}
\Lnode{restore}{5.5}{1.5}{Restore the columns}
\Lnode{trim}{0}{0}{Square lower bound}
\Tnode{disco}{7.1}{0}{Simple polygon hardness}
\edgeof{cut}{restore}\edgeof{restore}{disco}\edgeof{trim}{disco}
\end{proofmap}

\maptitle{scheme}{Bicriteria EPTASes in 2D}
\topic{Algorithm}Try several offsets of a coarse grid. Within each coarse square, cover only the material assigned to it, allowing jobs to reach over its boundary. Round placements to a finer grid. When a job may be disconnected, sweep the fine rows from bottom to top. Remember which selected squares still reach the current row. Once a square expires, only its cost matters. Keep the cheapest history for every surviving choice. Sum the costs and take the cheapest coarse grid.

\begin{plate}
\input{figs/disco-example}
\fcap{planar}{A 28-vertex polygon with six rectangular holes. Each selected square spans five fine steps in both directions. Job B has two components because the long hole crosses its entire width.}
\end{plate}

\topic{Example}The outer rectangle is $3.6$ by $2.35$, the fine spacing is $1/4$, and the enlarged side is $1.25$. The six shown placements fit in one coarse square. At least three are needed along the bottom and three more along the top, so the local solution is optimal. A unit-side solution needs at least eight by the same two edges. If connected jobs are required, split B into two. The other five intersections stay connected, giving seven jobs in all.

\topic{Connected jobs and long inputs}When connectedness matters, one placement can offer many components. The second algorithm searches for small improving exchanges using a sparse graph. For either rule, regions far apart with the same pattern of intersections can reuse a single recorded solution.

\begin{proofmap}
\Lnode{snap}{0}{2.9}{Finite demands}
\Lnode{dp}{4.8}{2.9}{Row sweep}
\Lnode{average}{10}{2.9}{Average shifts}
\Lnode{support}{0}{1.45}{Planar supports}
\Lnode{density}{4.8}{1.45}{Minor density}
\Lnode{fo}{4.8}{0}{Find exchanges}
\Lnode{event}{0}{-1.4}{Moving planes}
\Lnode{reuse}{4.8}{-1.4}{Reuse solutions}
\Tnode{scheme}{10}{0}{Planar schemes}
\edgeof{snap}{dp}\edgeof{snap}{support}\edgeof{support}{density}\edgeof{support}{fo}
\edgeof{density}{fo}\edgeof{fo}{scheme}\edgeof{average}{scheme}\edgeof{dp}{scheme}
\edgeof{event}{reuse}\edgeof{reuse}{scheme}
\draw[dep] (snap.north)--++(0,.34)-|(average.north);
\end{proofmap}

%% file: figs/unit.tex
% Three congruent ten-face extrusions. The input is their unseparated union.
\begin{tikzpicture}[x={(3.65cm,0cm)},y={(1.18cm,1.85cm)},z={(0cm,2.95cm)},line join=round]
\foreach \i/\tone in {0/lake,1/sand,2/blue!60!lake}{
 \begin{scope}[shift={({1.18*\i},0,0)}]
  \filldraw[wall,fill=\tone!53!white] (1,0,0)--(1,.8,0)--(1,.8,.42)--(1,0,.42)--cycle;
  \filldraw[wall,fill=\tone!56!white] (.32,0,0)--(.32,.26,0)--(.32,.26,.42)--(.32,0,.42)--cycle;
  \filldraw[wall,fill=\tone!38!white] (.32,.26,0)--(.68,.26,0)--(.68,.26,.42)--(.32,.26,.42)--cycle;
  \foreach \a/\b in {0/.32,.68/1}{
   \filldraw[wall,fill=\tone!34!white] (\a,0,0)--(\b,0,0)--(\b,0,.42)--(\a,0,.42)--cycle;}
  \filldraw[wall,fill=\tone!13] (0,0,.42)--(.32,0,.42)--(.32,.26,.42)--(.68,.26,.42)--(.68,0,.42)--(1,0,.42)--(1,.8,.42)--(0,.8,.42)--cycle;
  \node[lbl] at (.5,.54,.42) {Job \the\numexpr\i+1\relax};
  \draw[<->,>=Stealth,slate] (0,0,-.14)--node[below,lbl] {1} (1,0,-.14);
 \end{scope}}
\end{tikzpicture}

%% file: figs/hubs.tex
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth]
% Intervals at epsilon = 1/16.
\begin{scope}
\node[lbl,anchor=west] at (0,2.53) {\bfseries A\quad Separating two classes};
\draw[slate,<->] (.48,.62)--node[below,lbl] {combined span $19/16$} (6.18,.62);
\draw[slate,densely dotted] (.48,.62)--(.48,1.92) (6.18,.62)--(6.18,1.28);
\draw[lake,line width=3pt] (.48,1.92)--(4.98,1.92)node[right,lbl] {$I_0$};
\draw[sand,line width=3pt] (1.68,1.28)--(6.18,1.28)node[right,lbl] {$I_1$};
\draw[slate,densely dashed] (3.48,1.05)--(3.48,2.12) (4.68,1.05)--(4.68,2.12);
\end{scope}
\begin{scope}[shift={(7.95,0)}]
\node[lbl,anchor=west] at (0,2.53) {\bfseries B\quad One edge, three choices shown};
\draw[wire] (.45,1.26)--(2.28,1.26);
\foreach \y/\t/\c in {2.03/1/lake,1.26/2/sand,.49/3/blue!60!lake}{
 \draw[draw=\c,line width=1pt] (2.28,1.26)--(5.51,\y);
 \foreach \s in {.32,.61}{\filldraw[draw=\c,fill=white] ($(2.28,1.26)!\s!(5.51,\y)$) circle (2pt);}
 \node[markpt,fill=\c,label={[lbl]right:$h_{\t}$}] at (5.51,\y){};
}
\fill[ruby] (.45,1.26)circle(2.3pt) node[above,lbl]{tip};
\node[markpt,label={[lbl]below:junction}] at (2.28,1.26){};
\node[lbl] at (1.29,.86){stem};
\end{scope}
\draw[slate!35] (0,-.18)--(14.82,-.18);
\begin{scope}[shift={(0,-3.74)}]
\node[lbl,anchor=west] at (0,3.17) {\bfseries C\quad One coordinate excursion};
\draw[slate!45,thin] (.45,1.62)--(6.72,1.62);
\draw[wire] (.48,1.62)--(2.37,.57)--(4.48,2.43)--(6.47,1.62);
\foreach \x/\y in {.48/1.62,2.37/.57,4.48/2.43,6.47/1.62}\node[markpt,fill=lake] at (\x,\y){};
\node[lbl,above] at (.5,1.68){start};
\node[lbl,below] at (2.37,.52){low turn};
\node[lbl,right] at (4.55,2.43){high turn};
\node[lbl,below] at (6.47,1.56){end};
\end{scope}
\begin{scope}[shift={(7.95,-3.74)}]
\node[lbl,anchor=west] at (0,3.17) {\bfseries D\quad Sharing the auxiliary job};
\foreach \y in {.38,1.25,2.12}{
\draw[draw=lake!23,line width=5.5pt,line join=round] (.3,\y)--(1.3,\y-.22)--(2.47,\y+.29)--(3.55,\y);
\draw[wire] (.3,\y)--(1.3,\y-.22)--(2.47,\y+.29)--(3.55,\y);
\draw[sand,thick] (2.47,\y+.29)--(5.4,1.45);
\fill[sand] (2.47,\y+.29)circle(2pt);}
\node[markpt,fill=sand,label={[lbl]right:{remote\\hub}}]at(5.4,1.45){};
\node[lbl] at(4.69,2.43){spokes};
\end{scope}
\end{tikzpicture}

%% file: figs/boxes.tex
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \i/\w/\h/\lab/\tone in {0/1/1/{Cut at both lines}/lake,1/1.9/1/{Cut at the horizontal}/sand,2/1/1.7/{Cut at the vertical}/blue!60!lake,3/1.9/1.7/{Keep the footprint}/lake}{
\begin{scope}[shift={({3.77*\i},0)},x=1.64cm,y=1.64cm]
\def\shape{(.1,.1)--(1.9,.1)--(1.9,1.7)--(1.68,1.7)--(1.68,1.31)--(1.44,1.31)--(1.44,1.7)--(1.26,1.7)--(1.26,1.31)--(1.08,1.31)--(1.08,1.7)--(.62,1.7)--(.62,1.31)--(.35,1.31)--(.35,1.7)--(.1,1.7)--cycle}
\fill[ice] \shape;
\begin{scope}\clip (0,0) rectangle (\w,\h); \fill[\tone!48] \shape;\end{scope}
\draw[wall] \shape;
\draw[slate,densely dashed] (0,1)--(2,1) (1,0)--(1,1.85);
\fill[ruby] (.46,.48) circle (1.9pt);
\node[lbl] at (1,-.12) {\lab};
\end{scope}}
\end{tikzpicture}

%% file: figs/blocks.tex
\begin{tikzpicture}[x=.46cm,y=.46cm]
\begin{scope}
\draw[slate,dashed](0,0)rectangle(4,4);
\filldraw[wall,fill=mist](.5,.5)rectangle(3.5,3.5);
\foreach \x/\y in {2/2,.5/2,3.25/2,2/.5,2/3.25,4/2}{\filldraw[draw=lake,fill=lake!30](\x,\y)rectangle++(.25,.25);\fill[ink](\x,\y)circle(1.35pt);}
\draw[ruby,thick](2,2)--(4,2);
\node[lbl]at(2,-.87){Core and east test};
\end{scope}
\begin{scope}[shift={(7.5,0)}]
\draw[slate,dashed](3,-.15)--(3,4);
\foreach \i in {0,...,7}\draw[draw=lake,fill=mist](1+.5*\i,1.75)rectangle++(.5,.5);
\draw[wire](0,1.75)--(1,1.75) (5,1.75)--(6,1.75);
\fill[ink](0,1.75)circle(2pt) (6,1.75)circle(2pt);
\node[lbl]at(3,-.87){Straight connector};
\end{scope}
\begin{scope}[shift={(16.25,0)}]
\draw[slate,dashed](0,2)--(5,2) (2.5,-.15)--(2.5,4);
\foreach \i in {0,...,7}\draw[draw=lake,fill=mist](.5+.5*\i,.5*\i)rectangle++(.5,.5);
\node[lbl]at(2.5,-.87){Diagonal bend};
\end{scope}
\begin{scope}[shift={(24.8,0)}]
\draw[slate,dashed](0,2)--(5,2) (2.5,-.15)--(2.5,4);
\foreach \i in {0,...,7}\draw[draw=sand,fill=sand!20](1+.5*\i,.5*\i)rectangle++(.5,.5);
\foreach \i in {0,1,2,3,4}\draw[draw=ruby,fill=ruby!16](-.2+.42*\i,3.05)rectangle++(.42,.42);
\node[lbl]at(2.5,-.87){Readout and shift};
\end{scope}
\end{tikzpicture}

%% file: figs/wires.tex
\begin{tikzpicture}[x=.52cm,y=.52cm,>=Stealth]
\begin{scope}
\node[lbl,anchor=west]at(-1,10.8){\bfseries A\quad Routes at a crossing};
\foreach \i in {0,...,10}{
 \draw[draw=slate!55,fill=ice] (\i-.5,-.5)rectangle++(1,1);
 \draw[draw=slate!55,fill=ice] (-.5,\i-.5)rectangle++(1,1);}
\draw[->,ink] (-.76,0)--(10.82,0);
\draw[->,ink] (0,-.76)--(0,10.45);
\foreach \x/\y in {7/1,6/1,5/1,4/2,4/3,1/7,1/6,1/5,2/4,3/4,4/4,9/1,9/2,9/3,9/4,9/5,8/6,7/6,6/6,5/5,5/4,1/9,2/9,3/9,4/9,5/9,6/9,7/8,7/7,7/5,7/4,6/3,5/3}
 \draw[slate!50,fill=mist] (\x-.5,\y-.5)rectangle++(1,1);
\draw[wire,->] (7,1)--(5,1)--(4,2)--(4,3);
\draw[wire,->] (9,1)--(9,5)--(8,6)--(6,6)--(5,5)--(5,4);
\draw[sand,line width=1.1pt,->] (1,7)--(1,5)--(2,4)--(4,4);
\draw[sand,line width=1.1pt,->] (1,9)--(6,9)--(7,8)--(7,4)--(6,3)--(5,3);
\draw[ruby,thick,densely dashed] (7,1)--(8,0)--(9,1) (1,7)--(0,8)--(1,9);
\foreach \x/\y/\name in {7/1/t,8/0/z,9/1/u,1/7/s,0/8/w,1/9/r,4/3/a,4/4/c,5/3/b,5/4/d}
 \node[font=\small,fill=white,inner sep=.6pt,text=ink]at(\x,\y){$\name$};
\foreach \i in {7,9}{\fill[ruby] (\i,-.5)circle(1.65pt) (-.5,\i)circle(1.65pt);}
\node[lbl]at(4.7,-1.33){Row in teal, column in orange};
\end{scope}
\begin{scope}[shift={(14,0)}]
\node[lbl,anchor=west]at(-.6,10.8){\bfseries B\quad Equality test, labels 3 and 3};
\begin{scope}[shift={(0,2)},scale=1.06]
\fill[ink!13] (0,0)rectangle(6,6);
\foreach \i in {0,...,5}\fill[white](\i,\i)rectangle++(1,1);
\draw[step=1,slate,thin](0,0)grid(6,6);
\draw[wall] (0,0)rectangle(6,6);
\node[lbl]at(3,-.9){Fixed cells};
\node[lbl,above]at(3,6.22){allowed pairs in white};
\end{scope}
\begin{scope}[shift={(7.7,2)},scale=1.06]
\fill[lake!30](0,0)rectangle(6,3);
\fill[sand!32](4,3)rectangle(6,6);
\fill[blue!20](0,3)rectangle(3,6);
\fill[slate!18](3,4)rectangle(4,6);
\draw[step=1,slate!70,thin](0,0)grid(6,6);
\draw[wall](0,0)rectangle(6,6);
\draw[ruby,very thick](3,3)rectangle(4,4);
\foreach \x/\y/\t in {2.5/1.5/a,5/4.5/b,1.5/4.5/c,3.5/5.1/d}
 \node[fill=white,inner sep=1.2pt] at(\x,\y){$\t$};
\node[lbl]at(3,-.9){Available strips};
\node[lbl,above]at(3,6.22){one open cell missed};
\end{scope}
\node[lbl]at(7,-1.33){A cell edge belongs to the retained grid};
\end{scope}
\end{tikzpicture}

%% file: figs/bands.tex
\begin{tikzpicture}[x=.45cm,y=.45cm,>=Stealth]
\begin{scope}
\foreach \j in {0,1,2}{
\draw[lake,thick,rounded corners=2pt] (-1-\j,1+1.2*\j)--(6+\j,1+1.2*\j)--(6+\j,-1-\j)--(-1-\j,-1-\j)--cycle;
\draw[->,thick,lake](-.95,1+1.2*\j)--(-.23,1+1.2*\j);
\draw[sand,thick,rounded corners=2pt] (.7+1.65*\j,-1.5-\j)--(.7+1.65*\j,4.1+\j)--(-1.5-\j,4.1+\j)--(-1.5-\j,-1.5-\j)--cycle;
\draw[->,thick,sand](.7+1.65*\j,-.7)--(.7+1.65*\j,.12);
\foreach \i in {0,1,2}{\filldraw[draw=ink,fill=white](.7+1.65*\j,1+1.2*\i)circle(2pt);}}
\node[lbl]at(2,-4.65){One closed route per label};
\end{scope}
\begin{scope}[shift={(12,0)}]
\draw[slate!45,step=1] (0,-2)grid (7,5);
\filldraw[wall,fill=ice](0,-2)rectangle(3,1);
\filldraw[wall,fill=ice](5,3)rectangle(7,5);
\draw[wire](1,0)--(3,0)--(3,1) (5,3)--(6,3)--(6,4);
\filldraw[wall,fill=mist](3,1)rectangle(4,2) (4,2)rectangle(5,3);
\fill[ink](1,0)circle(2pt) (6,4)circle(2pt);
\node[lbl]at(3.5,-4.65){Join the two roots};
\end{scope}
\draw[arr](19.6,1.5)--(20.85,1.5);
\begin{scope}[shift={(21.7,0)}]
\draw[slate!45,step=1] (0,-2)grid (7,5);
\foreach \a/\b/\c/\d in {-.17/-2.17/3.17/1.17,4.83/2.83/7.17/5.17,2.83/.83/4.17/2.17,3.83/1.83/5.17/3.17}{\fill[lake!32](\a,\b)rectangle(\c,\d);}
\draw[slate,dashed] (0,-2)rectangle(3,1) (5,3)rectangle(7,5) (3,1)rectangle(4,2) (4,2)rectangle(5,3);
\foreach \x/\y in {3/1,4/2,5/3}\fill[ruby](\x-.17,\y-.17)rectangle++(.34,.34);
\node[lbl]at(3.5,-4.65){Expand, then rescale};
\end{scope}
\end{tikzpicture}

%% file: figs/cuts.tex
\begin{tikzpicture}[x=.57cm,y=.57cm]
\foreach \x in {0,14.6}{
\begin{scope}[shift={(\x,0)}]
\filldraw[wall,fill=ice](0,0)rectangle(12,7);
\foreach \a/\b/\c/\d in {2/1/5/2,1/4/6/6,8/2/10/5}
 \filldraw[wall,fill=white](\a,\b)rectangle(\c,\d);
\ifnum\pdfstrcmp{\x}{0}=0
 \foreach \a/\b/\c in {2.0625/2/4,1.125/6/7,8.1875/5/7}
   \draw[->,>=Stealth,ruby,line width=1.25pt](\a,\b)--(\a,\c);
 \node[lbl]at (6,-.7){Join each hole upward};
\else
 \foreach \a/\b/\c in {2.0625/2/4,1.125/6/7,8.1875/5/7}{
 \draw[white,line width=3.9pt] (\a,\b-.08)--(\a,\c+.08);
 \draw[ruby,line width=.65pt] (\a-.115,\b)--(\a-.115,\c) (\a+.115,\b)--(\a+.115,\c);}
 \foreach \j in {0,...,11}\draw[lake,dashed,thin] (\j+.7,-.17)--(\j+.7,7.17);
 \node[lbl] at (6,-.7){Sample at a common offset};
\fi
\end{scope}}
\end{tikzpicture}

%% file: figs/frame.tex
\begin{tikzpicture}[x=3.35cm,y=2.45cm]
\foreach \x in {0,2.5}{
\begin{scope}[shift={(\x,0)}]
\fill[lake!26] (0,0)rectangle(1,1);
\fill[blue!14] (1,0)rectangle(2,1);
\draw[wall](0,0)rectangle(2,1);
\draw[ink,dashed](1,0)--(1,1);
\filldraw[fill=white,wall](.4,.3)rectangle(1.6,.7);
\ifnum\pdfstrcmp{\x}{0}=0
\node[lbl]at(1,.5){hole};
\node[lbl]at(1,-.19){Two connected jobs};
\else
\fill[sand!55](.45,.706)rectangle(.995,.993);
\fill[white](.411,.69)rectangle(.45,1.01);
\draw[wall](.411,.7)--(.411,1) (.45,.7)--(.45,1);
\node[lbl] at(.72,.85){third job};
\node[lbl]at(1,-.19){A cut separates the upper strip};
\fi
\end{scope}}
\end{tikzpicture}

%% file: figs/disco-example.tex
\begin{tikzpicture}[x=1.82cm,y=1.82cm]
\def\holes{.28/.37/.75/.81,1.09/.48/2.66/.74,2.91/.25/3.26/.77,.38/1.56/.95/2.08,1.54/1.5/1.98/1.91,2.81/1.8/3.34/2.12}
\foreach \o in {0,4.53}{
\begin{scope}[shift={(\o,0)}]
\ifnum\pdfstrcmp{\o}{0}=0
\fill[ice] (0,0) rectangle (3.6,2.35);
\foreach \i in {0,...,15}\draw[slate!38,very thin] (.25*\i,0)--(.25*\i,2.5);
\foreach \i in {0,...,10}\draw[slate!38,very thin] (0,.25*\i)--(3.75,.25*\i);
\draw[lake,densely dashed,thick] (0,1.25)--(3.75,1.25);
\node[lbl] at (1.8,-.24) {Mark open grid squares meeting the interior};
\else
\foreach \x/\y/\tone in {0/0/lake,1.25/0/sand,2.5/0/blue!60!lake,0/1.25/blue!60!lake,1.25/1.25/lake,2.5/1.25/sand}{
\draw[slate,dashed,fill=\tone!10] (\x,\y) rectangle ++(1.25,1.25);
\begin{scope}\clip (0,0)rectangle(3.6,2.35);\fill[\tone!42] (\x,\y)rectangle++(1.25,1.25);\end{scope}}
\draw[wall] (0,1.25)--(3.6,1.25) (1.25,0)--(1.25,2.35) (2.5,0)--(2.5,2.35);
\node[lbl] at (1.8,-.24) {Six jobs, with job B in two parts};
\foreach \x/\y/\t in {.63/1.025/A,1.86/.25/B,1.86/1.025/B,3.04/1.025/C,.21/1.83/D,2.2/1.83/E,3.05/1.5/F}\node[lbl] at (\x,\y) {\bfseries\t};
\fi
\draw[wall] (0,0)rectangle(3.6,2.35);
\foreach \xa/\ya/\xb/\yb in \holes{\filldraw[fill=white,wall] (\xa,\ya) rectangle (\xb,\yb);}
\end{scope}}
\end{tikzpicture}

%% file: sections/logarithmic.tex
\clearpage
\section{A single criterion logarithmic approximation}\label{sec:log}
\backmap{log}
\begin{theorem}\statement{t:log}
On rational polyhedral solids, a Las Vegas algorithm for \SC returns at most $O(\log(2+n))\OPT_1(P)$ \Use{piece}{pieces} in unit cubes. Its expected bit complexity is polynomial in $L$ and $\OPT_1(P)$.
\end{theorem}

The difficulty is that the positions needed for an optimum may have no short list that one can enumerate. We first bound the bits needed to describe a position. We then count positions implicitly. The size of this description enters the running time, while the approximation depends on how many different ways a point can meet a short sample.

\subsection{Localizing only the demand}
A \Def{cell}{grid cell} here is a closed axis-parallel unit cube with integral lower corner. It is \Def{occupied}{occupied} if its interior meets $P^\circ$. For such a cube $D$, define the \Def{demand}{local demand} to be $U_D=\cl(P^\circ\cap D^\circ)$. Write $k_D$ for the fewest \cpieces of unit side covering $U_D$. They may extend anywhere in $P$.

\begin{lemma}\statement{l:local}
The sets $U_D$ cover $P$, $\sum_D k_D\le 8\OPT_1(P)$, and $k_D=O((n+1)^3)$. All \Use{occupied}{occupied} cells can be listed in time polynomial in $L$ and $\OPT_1(P)$.
\end{lemma}
\begin{proof}
Points off the grid planes are dense in $P^\circ$. In an optimum completed inside its boxes, for each $D$ keep just the members whose box interiors meet $D^\circ$. They cover all points of $P^\circ\cap D^\circ$ off the box boundaries and hence all of $U_D$. A unit interval meets at most two open unit intervals of the integer grid, giving the factor eight.

Take the supporting planes of the input triangles, adding cutting planes through their edges to delimit each triangle, and the six planes of $D$. This uses $O(n+1)$ planes. Their arrangement has $O((n+1)^3)$ relatively open faces of all dimensions, by inserting planes one at a time and counting the planar subdivision on each. Each component of $P^\circ\cap D^\circ$ contains a full-dimensional face, and no such face meets two components. Complete inside $D$ itself to obtain the bound. The projection of $P$ on each axis is an interval covered by $\OPT_1(P)$ unit intervals. Scanning its integer bounding box and testing each cell by the arrangement therefore suffices.
\end{proof}

\subsection{Recovering a cover from signs}
Fix $D$ and translate its lower corner to the origin. For a list of oriented planes, a \Def{label}{sign label} gives the sign $-,0,+$ of every defining affine form at a point. A nonempty set of points with one \Use{label}{sign label} is a relatively open convex face. Its closure consists of the realized \Use{label}{labels} obtained by replacing some strict signs by zeros. Indeed, the segment from a point with the weakened signs to any point with the original signs immediately enters the original face.

\begin{lemma}\statement{l:event}
Suppose $m$ spatial forms have fixed normals and offsets affine in parameters $a$. One can compute polynomially many affine forms in $a$ whose signs determine the realized spatial \Use{label}{sign labels}. The coefficients have polynomial bit length for rational data. Keeping these signs preserves the components of every open set specified by the \Use{label}{labels}, the \Use{label}{labels} of their closures, and all inclusions between unions of these closures.
\end{lemma}
\begin{proof}
Start with both orientations of every row. For a prescribed spatial \Use{label}{label} use a strict inequality for a nonzero sign and two weak inequalities for a zero. Eliminate one spatial coordinate at a time. Retain rows independent of the coordinate and compare each lower bound with each upper bound, strictly if either endpoint is strict. These comparisons are necessary and sufficient, including one-sided and singleton intervals. The eliminated coefficient is constant, so rows stay affine. Generate the pool of all possible comparisons without committing to a \Use{label}{label}, allowing either strictness. Three rounds of at most quadratic growth per round give polynomially many final forms. A \Use{label}{label} is realized exactly when its particular terminal tests pass. Only constantly many arithmetic layers affect a coefficient.

For a union of faces, join included \Use{label}{labels} when one face is incident to the other in its closure. A graph component has connected union by the segment argument. Its union is relatively closed in the specified set, since all included faces of its closure are joined to it. There are finitely many components, so it is relatively open as well. Taking closures uses the same face rule. This proves the transport claims without assuming general position.
\end{proof}

The fixed input planes in \lem{local} suffice to \Use{label}{label} $P^\circ$. Each boundary triangle is a union of faces. A face avoiding the boundary is entirely inside or outside, determined for instance by ray parity from a representative. For any proposed family one can enumerate the realized \Use{label}{labels} in polynomial time in its size and the data length. Insert a plane, try the three refinements of each surviving \Use{label}{label}, and retain the feasible ones by linear programming. Strict feasibility in a bounded region is tested by maximizing a shared slack capped at one. One may clip all computations to a larger fixed box containing $P$ in its interior. These operations also supply rational representatives.

\begin{lemma}\statement{l:code}
One can compute an integer $H$ with $\log(2H)=\poly(L)$ such that some minimum local solution uses cube corners
\[
       a=(p_1,p_2,p_3)/q,\qquad
       1\le q\le H,\quad |p_i|\le q,\quad (q,p_1,p_2,p_3)\in\Z^4 .
\]
\end{lemma}
\begin{proof}
Let $B$ be the number of open three-dimensional faces inside $D^\circ\cap P^\circ$ from \lem{local}. Use $B$ moving unit cubes, padding a minimum solution by repetitions. Each necessary cube meets $D^\circ$ in positive volume, by minimality and density. Its lower corner thus lies in $[-1,1]^3$. Apply \lem{event} to all input, cell and moving cube planes together. This simultaneous choice preserves which components, taken in their full cubes, cover $U_D$.

Clear denominators of the resulting parameter rows. Replace the strict signs of the unknown solution by a common margin $t$, impose the zero signs as equations, and maximize $t$ with $0\le t\le1$ and the corner bounds. A positive margin is feasible. At an optimal vertex in dimension $d'=3B+1$, Cramer's rule bounds the common denominator by $H=d'! A^{d'}$, where $A\ge1$ bounds the absolute integral row entries including the margin coefficient and constants. This bound can be computed before knowing any signs. Its logarithm is polynomial. Transport the chosen components and remove the padding.
\end{proof}

\subsection{Counting weighted candidates}
A \Def{code}{candidate code} consists of one admissible integer quadruple of \lem{code} and one component of the open intersection for that translation. To index components, order them by the lexicographically least full-dimensional \Use{label}{sign label} they contain in the arrangement of the fixed input, $D$, and this one cube. Keep distinct \Use{code}{codes} even when they represent the same \cpiece. Write $M$ for their total number. We have $1\le M\le H(2H+1)^3 O((n+1)^3)$.

A list $Y$ of previously returned points, with repetitions, assigns each \Use{code}{code} $c$ weight $2^{r(c)}$, where $r(c)$ counts entries of $Y$ in its closed region $Q_c$. Write $W$ for total weight and $R_x=\{c:x\in Q_c\}$.

\begin{lemma}\statement{l:count}
For a rational history $Y$, one can compute $W$, compute the weight of $R_x$ for any additional rational $x$, and draw a \Use{code}{code} with probability $2^{r(c)}/W$ in expected polynomial bit time in $L$ and the total query and history length.
\end{lemma}
\begin{proof}
Add three coordinate planes through every queried point so that each is a named singleton face. Use \lem{event} with one moving cube and enumerate the parameter arrangement inside $[-1,1]^3$, including lower-dimensional faces. This arrangement has polynomial size since the parameter dimension is three. Within a face the component indices and every hit are fixed. To keep the indices defined above, forget the added coordinates of the refined \Use{label}{labels}, collecting the original full-dimensional \Use{label}{labels} in each component. Equivalently include the unrefined event system too.

For a parameter face substitute $a=p/q$ in its rational inequalities and clear denominators. For example, an integral row $\alpha\cdot a<\beta$ becomes $\alpha\cdot p\le\beta q-1$. Impose the bounds of \lem{code}. This is a bounded polytope in four variables. Barvinok's fixed-dimensional counting theorem~\cite{barvinok} gives the number $N$ of integer points in polynomial bit time. For each component index at a representative of the face, the contribution is $N2^r$, where $r$ is its hit count. Sum all contributions, or just those hitting $x$. The extra query is excluded from $r$.

Choose a face and index proportional to this integer mass. Conditional on that choice, unrank a uniform integer point by bisecting each coordinate range and counting the points on one side. There are $O(\log(2H))$ such calls. A uniform integer below any positive bound is obtained from fair bits by rejection with expected fewer than two attempts. The total mass has $O(\log(2M)+|Y|)$ bits. This proves the stated law including all multiplicities.
\end{proof}

\subsection{Sampling and certification}
For a list of $t$ \Use{code}{codes}, a \Def{trace}{trace} of $x$ is the subset of list positions whose \Use{piece}{pieces} contain $x$. The overlaid input and $6t$ cube planes give at most $A(n+t+1)^3$ such subsets, for an absolute $A$. This counts boundary points too, by the closure rule. A sample is a \Def{net}{$\lambda$-net} if it meets every range $R_x$ of probability at least $\lambda$.

\begin{lemma}\statement{l:net}
For any distribution on \Use{code}{codes} and integer $k\ge1$, an independent sample of $s=\lceil Ck\log(2+n+k)\rceil$ \Use{code}{codes} is a \Use{net}{$1/(2k)$-net} with probability at least $1/2$, for an absolute sufficiently large $C$.
\end{lemma}
\begin{proof}
Put $\lambda=1/(2k)$. If the first sample misses a heavy range, fix one such range. A second independent sample of the same size hits it at least $\lambda s/2$ times with probability at least $1/2$ by the binomial lower-tail bound for $\lambda s\ge 8\log 2$. Equivalently, randomly split the combined list into equal halves. For a fixed \Use{trace}{trace} of size $j\ge\lambda s/2$, the probability of falling entirely in the second half is at most $2^{-j}$, by sampling positions without replacement. A union bound makes the failure probability at most
\[
             2 A(n+2s+1)^3\,2^{-s/(4k)}.
\]
This is at most $1/2$ for the stated choice. The possible ranges are finite because the \Use{code}{codes} are finite. Their number and the magnitude of $H$ do not enter the sample size.
\end{proof}

\begin{lemma}\statement{l:update}
For guess $k$, there is a procedure returning a verified local solution of size at most $s$ or certifying $k<k_D$. Its expected number of sampling trials is $O(k\log(2M))$.
\end{lemma}
\begin{proof}
Use the doubling method of Br\"onnimann and Goodrich~\cite{bg}. Start with empty $Y$. Draw the sample from the current weights. Overlay just its cubes with the fixed planes. If every open three-dimensional face inside $P^\circ\cap D^\circ$ is covered, return the sample. This suffices by closure. Otherwise select a rational point $x$ from a missed face. If $R_x$ has weight at least $W/(2k)$, discard the sample and redraw. Otherwise append $x$ to $Y$, doubling the weights on $R_x$.

After $u$ updates, $W\le M(1+1/(2k))^u\le M\exp(u/(2k))$. If $k\ge k_D$, a fixed solution of at most $k$ \Use{code}{codes} from \lem{code} hits all update points, so one of its \Use{code}{codes} has weight at least $2^{u/k}$. Consequently
\[
                 u(\log 2-1/2)\le k\log M .
\]
At $8k\lceil\log_2(2M)\rceil$ updates, certify that $k$ was too small. A trial yielding a \Use{net}{net} either returns a solution or makes an update. By \lem{net} the conditional expected number of draws of a fresh sample before either event is at most two at every stage.
\end{proof}

\begin{proofof}{\thm{log}}
If $D^\circ\cap P^\circ$ is connected, return its closure immediately for this cell. Otherwise try $k=1,2,4,\ldots$ with fresh weights until a sample passes. The first successful guess is less than $2k_D$. By \lem{local}, $\log(2+n+k)=O(\log(2+n))$ at all these guesses. Summing gives the theorem.

For the bit bound, each new witness comes from a bounded spatial arrangement whose planes are input planes and sampled cube planes with bit length bounded by \lem{code}. A constant-dimensional slack program therefore produces a point of polynomial bit length independent of previous witness denominators. This prevents repeated refinement from accumulating precision. The update cap, \lem{count} and the arrangement enumeration give expected polynomial local cost. The initial count $M$ is obtained with empty history. List cells as in \lem{local} and reconstruct each chosen component by its spatial \Use{label}{labels}. All acceptance tests are exact.
\end{proofof}

The bit bound uses rational input twice, to count \Use{code}{codes} and to bound $\log M$. It does not imply a strongly polynomial bound on a real RAM with unrestricted coordinates.

%% file: sections/tradeoff.tex
\Needspace{13\baselineskip}
\section{3D Hardness under side-length augmentation}\label{sec:gap}
\backmap{gap}
A \Def{hyper}{$k$-partite, $k$-uniform hypergraph} $H$ has a specified partition of its vertices into $k$ classes, and every edge contains one vertex per class. A \Def{vc}{vertex cover} meets every edge. Write $\tau(H)$ for its minimum size.

\begin{theorem}\statement{t:gap}
Fix rational $0<\eps\le1/16$. Put $m=1+\lfloor1/(8\eps)\rfloor$ and $k=m^3$. For general three-dimensional \SC it is NP-hard to achieve an $(\alpha,1+\eps)$ \Use{bi}{bicriteria guarantee} for any fixed
\[
                  \alpha<k/2-1+1/(2k).
\]
The solids fit in a cube of side length two and may have handles.
\end{theorem}

The reduction must let a single unit cube connect many occurrences of a chosen vertex. At the same time, a slightly larger cube must be unable to switch classes along a path. We encode a class by three intervals and force each path to visit their endpoints.

\subsection{The graph and its geometric realization}
Index the classes by triples $t\in\{0,\ldots,m-1\}^3$. Set
\[
 a_i=-5/8+4i\eps,\qquad I_i=[a_i,a_i+1-\eps],\qquad
 B_t=\prod_{d=1}^3 I_{t_d}.
\]
All intervals contain $0$ and $1/4$ in their interiors. Two distinct intervals together span at least $1+3\eps$. Let $q=(1/4,1/4,1/4)$ and $\rho=\eps/100$. All positions below are nominal. We perturb each vertex by less than $\rho$ in maximum norm, keeping different graph vertices distinct even when their prescribed positions agree.

For each edge $e$ of $H$, add a \Use{stem}{stem} from a \Use{tip}{tip} $w_e$ at the origin to a junction $b_e$ at $q$. Put a \Use{hub}{vertex hub} $h_v$ at $q$ for each nonisolated vertex $v$. For each incidence $v\in e$ of class $t$, build a private \Use{path}{incidence path} from $b_e$ to $h_v$. It consists of three consecutive \Use{stage}{stages}. \Use{stage}{Stage} $d$ leaves $q$, changes coordinate $d$ to the low endpoint of $I_{t_d}$, then to its high endpoint, and returns to $q$. Join consecutive vertices by segments. Consecutive \Use{stage}{stages} share one vertex. Their other intermediate vertices are private.

For each $(t,d)$ make one \Use{remote}{remote hub} by setting the cyclic successor coordinate of $d$ in $q$ to $9/8$. Join every corresponding high turn to it by one \Use{spoke}{spoke}. These additional edges will cover the paths economically even when their vertices are unselected. Assume at least one hyperedge, removing isolated vertices. The graph is connected since every hyperedge reaches the shared \Use{remote}{remote hubs} of all classes.

\begin{lemma}\statement{l:tube}
The graph admits a polynomial-time rational thickening to a solid $P$ in a box of side two. Each graph edge has a closed tube of radius less than $\rho$. Nonincident tubes are disjoint, incident tubes meet only within $\rho$ of their joint, and each \Use{tip}{tip} belongs only to its own \Use{stem}{stem} tube.
\end{lemma}
\begin{proof}
Insert vertices one at a time, avoiding the points, lines through pairs, and planes through triples of earlier vertices. For each prescribed open neighborhood, a rational $J$-by-$J$-by-$J$ lattice with $J$ larger than the number of excluded flats suffices, since each flat rules out at most $J^2$ points. Thus no nonincident segments cross and no three vertices are collinear.

For a segment $a$ take the Minkowski sum $T_a=a+[-h,h]^3$ and union these tubes. The first forbidden contact occurs at a positive width by compactness and the embedding. Find a safe rational width by minimizing $h$ for each pair using linear constraints for membership in both tubes. For incident pairs add in turn each of six signed coordinate inequalities expressing distance at least $\rho$ from the joint. For a forbidden \Use{tip}{tip} fix the test point. Take less than the least feasible threshold and $\rho$.

For clarity about the boundary, surround each joint by a disjoint small rational box inside its $\rho$-neighborhood missing all nonincident segments. Choose the aspect ratios so incident rays leave through face interiors. This requires avoiding finitely many equalities between exit times. Shrink $h$ further so the exits are disjoint polygons on those faces and all pairwise overlaps lie inside the joint boxes. The same linear clearance tests, now using the box faces and edges, suffice. The portion in each box is star-shaped with a full-dimensional kernel around its joint, hence is a polyhedral ball by radial projection. Outside the boxes the portions are disjoint convex tubes joining separate disks. This gives a manifold boundary, with possible handles. The interior is connected. The extent is at most $9/8+5/8+4\rho<2$ per axis. All tests involve polynomially many rational data of polynomial bit length. An arrangement of the tube faces computes the boundary in polynomial time.
\end{proof}

\subsection{What a connected job can reach}
\begin{lemma}\statement{l:trace}
If a closed connected subset $K\subset P$ in a cube $C$ meets two \Use{tip}{tips}, the embedded graph contains a path between them inside $C^+=C+[-\rho,\rho]^3$.
\end{lemma}
\begin{proof}
The nonempty sets $K\cap T_a$ are closed in $K$ and form a finite cover. Their intersection graph is connected, since a disconnected graph would separate $K$ into two closed disjoint sets. Take a chain between the unique end tubes. Every transition occurs within $\rho$ of a joint by \lem{tube}, so that joint is in $C^+$. Consecutive joints lie on the same segment. Join them there, also joining the first and last \Use{tip}{tips}. Convexity of $C^+$ keeps the resulting walk inside it.
\end{proof}

\begin{lemma}\statement{l:star}
All hyperedges whose \Use{tip}{tips} belong to one connected job of side $1+\eps$ have a common vertex, provided the list is nonempty.
\end{lemma}
\begin{proof}
A single edge is immediate. Otherwise fix a \Use{tip}{tip} and apply \lem{trace} from it to every other \Use{tip}{tip} using the same cube. The enlarged cube cannot reach a \Use{remote}{remote hub}, since
$9/8-2\rho>1+\eps+2\rho$. Its \Use{spoke}{spokes} are therefore useless on simple paths between \Use{tip}{tips}. Such paths pass from junction to hub along entire \Use{path}{incidence paths}. Two different classes would force span at least $1+3\eps-2\rho>1+\eps+2\rho$ along some axis. Only one class can occur. Keeping just this class leaves a disjoint union of stars after contracting each incidence to one edge, because each hyperedge has exactly one vertex of that class. All reached edges belong to one star.
\end{proof}

\begin{lemma}\statement{l:aux}
With $D=[-7/8,1/8]^3$, the minimum number of jobs covering $\cl(P^\circ\cap D^\circ)$ is $\tau(H)$ at both side lengths. For the whole solid,
\[
      \tau(H)\le\OPT_{1+\eps}(P)\le\OPT_1(P)\le\tau(H)+3k.
\]
\end{lemma}
\begin{proof}
For each vertex $v$ of a minimum \Use{vc}{vertex cover}, take all its incident paths and the \Use{stem}{stems} of their hyperedges, with their tubes. These meet through $h_v$ and have connected interior. Before perturbation the geometry lies in $B_t$. Its widths grow by less than $4\rho$, so it still fits a unit cube. These jobs cover every \Use{stem}{stem}. For each $(t,d)$ take all corresponding \Use{stage}{stages} and their \Use{spoke}{spokes} together. They meet through the common \Use{remote}{remote hub}, and nominal widths are $1-\eps,7/8,0$ in cyclic order. This costs $3k$ more jobs.

All \Use{tip}{tips} lie in $D^\circ$. Every nonstem segment keeps at least one nominal coordinate at $1/4$ throughout. Even after thickening, that coordinate exceeds $1/8$. The \Use{stem}{stems} alone thus suffice for the demand in $D$. For either demand, choose one common vertex per job meeting a \Use{tip}{tip} by \lem{star}. This covers all hyperedges and proves both lower bounds.
\end{proof}

\begin{proofof}{\thm{gap}}
Sachdeva and Saket~\cite[Theorem~1.4]{saket} give NP-hardness of approximating the \Use{vc}{vertex cover} minimum below $k/2-1+1/(2k)$ for fixed $k\ge4$ with the partition supplied. Take $r$ disjoint copies of $H$ using the same classes and build the solid once, sharing the $3k$ \Use{remote}{remote hubs}. By \lem{aux}, the geometric output has at most $\alpha(r\tau(H)+3k)$ jobs. Extract a vertex for each job meeting a \Use{tip}{tip}. The cheapest copy uses at most $\alpha\tau(H)+3\alpha k/r$ vertices. Since $\tau(H)\ge1$, a sufficiently large constant $r$ places the ratio strictly below the hardness threshold. Equivalently one can distinguish the two sides of the gap by the output count. Finally $k=\Theta(\eps^{-3})$, yielding the asserted dependence.
\end{proofof}

%% file: sections/fast.tex
\Needspace{13\baselineskip}
\section{A fast grid algorithm in three dimensions}\label{sec:fast}
\backmap{fast}
\begin{theorem}\statement{t:fast}
Let $0<\eps\le1$, $b=\lceil1/\eps\rceil$, and $K=\OPT_1(P)$. On a solid with triangulated boundary, a deterministic algorithm returns at most $(b+1)^3 K$ connected jobs of side at most $1+\eps$. After $O(n)$ preprocessing one can list the jobs, each specified by a cube and a component identifier, with worst-case \Use{delay}{delay}
\[
                   T=O\bigl(b^6 n\log(2+bn)\bigr)
\]
and $O(KT)$ total operations. The same \Use{delay}{delay} bound suffices to recover all choices meeting any specified elementary grid cube in positive volume, independently of $K$. Explicit boundary meshes cost $O(n^2)$ additional operations in total.
\end{theorem}

We count arithmetic, comparison and integer-index operations. Numbers have polynomial bit length. Word-sized rational coordinates, parameters and indices suffice on a word RAM using a constant number of words per geometric quantity. The \Use{delay}{delay} is \Use{fpt}{FPT} in $1/\eps$ and nearly linear in $n$. Total time is subcubic in $n+K$, and in $n$ alone if, for example, $K=O(n)$. With unbounded diameter even the list length can exceed $n^3$. The algorithm never needs $K$.

\subsection{One decision per component}
Let $h=1/b$. Subdivide space by a translated grid of spacing $h$. A \Def{voxel}{voxel} is one open elementary cube. For a \Use{voxel}{voxel} $V$, each connected component of $P^\circ\cap V$ is an \Def{atom}{atom}. A \Def{window}{window} is a closed grid box spanning $b+1$ \Use{voxel}{voxels} in each direction. Its candidates are its \cpieces. Each \Use{atom}{atom} lies entirely in or entirely outside any given candidate, since a \Use{window}{window} containing an interior point of the \Use{voxel}{voxel} contains the whole \Use{voxel}{voxel} and the \Use{atom}{atom} is connected.

\begin{lemma}\statement{l:round}
At most $K$ candidates suffice to cover all \Use{atom}{atoms}. Every \Use{atom}{atom} is contained in exactly $(b+1)^3$ candidates counted by placement and component.
\end{lemma}
\begin{proof}
Round every coordinate of an optimal cube's lower corner down to the grid. The corresponding \Use{window}{window} has side $1+h$ and contains the cube. Complete the old job in this \Use{window}{window}. Conversely a fixed \Use{voxel}{voxel} has $b+1$ possible starting grid indices in each coordinate, and the \Use{atom}{atom} determines exactly one component at each placement. Other components cannot meet it, since the \Use{atom}{atom} is open.
\end{proof}

\begin{lemma}\statement{l:charge}
While some \Use{atom}{atom} is uncovered, take all candidates containing it. This gives a cover of $P$ with at most $(b+1)^3 K$ jobs.
\end{lemma}
\begin{proof}
Each iteration takes a previously unselected member of the fixed benchmark in \lem{round}. There are at most $K$ iterations. All \Use{atom}{atoms} together are dense in $P$, and selected sets are closed. The argument uses the frequency of one open \Use{atom}{atom}. An unrestricted point may lie in many possible translates.
\end{proof}

\subsection{Clipping without a three-dimensional arrangement}
We give details of the implementation since enumerating triples of supporting planes would lose the desired time bound. Use a generic rational shift of the grid. Here generic means that the relative interiors of input simplices and grid faces meet transversely or are disjoint. Thus no input vertex lies on a grid plane, no input edge hits a grid line, and no input triangle contains a grid vertex.

\begin{lemma}\statement{l:shift}
A suitable shift can be chosen deterministically in $O(n)$ arithmetic operations. The number $Z$ of \Use{voxel}{voxels} meeting $P^\circ$ is at most $(b+1)^3 K$.
\end{lemma}
\begin{proof}
Scale by $b$ so the grid has unit spacing. For each simplex and each subset of coordinate axes, project its affine hull onto those axes. If that projection is proper, choose a nonzero integer normal $a$ and integer constant $c$ giving a containing hyperplane $a\cdot x=c$. Clear denominators using only the vertices of this simplex. Extend $a$ by zeros and let $A\ge1$ bound all absolute normal entries. With $t=1/(8A+8)$ choose shift $(t,t^2,t^3)$. Its dot product with each such normal is nonzero by dominance of the first nonzero term, and has magnitude less than one. Adding integral grid indices cannot give $c$. For a surjective projection transversality is automatic. Undo the scaling.

Each optimal cube meets at most $b+1$ \Use{voxel}{voxel} interiors per axis in positive length. Every counted \Use{voxel}{voxel} meets some cube interior by openness, proving the bound.
\end{proof}

\begin{lemma}\statement{l:clip}
For one \Use{voxel}{voxel}, the \Use{atom}{atoms} and their incidences with open material patches on the six faces can be represented in $O(n\log(2+n))$ operations and $O(n)$ space. Face incidences identify adjacent \Use{atom}{atoms} across neighboring \Use{voxel}{voxels}.
\end{lemma}
\begin{proof}
Clip the oriented input triangles against the closed \Use{voxel}{voxel}. Each gives a convex patch of constant complexity or nothing. On each face the boundary traces are noncrossing segments, with common endpoints identified. Subdivide the face into inside and outside patches. One implementation sorts the endpoints and builds a planar vertical decomposition, using a consistent in-face direction and breaking ties symbolically. Each endpoint shoots at most two extensions to its neighboring segments in sweep order. This takes linear space and $O(n\log(2+n))$ time. Mark the material side along each trace from the input orientation and propagate across artificial cuts. If there is no trace, one point-in-solid test suffices. This can use a ray with symbolic directional perturbation and one test per triangle. Neighboring \Use{voxel}{voxels} share the same face subdivision.

Glue the material patches of the six faces to the clipped triangles, subdividing common edges consistently. Transversality makes the result a closed oriented polyhedral surface, possibly disconnected. Locally the new edges cut the input surface across one grid face or across two independent faces. The excluded lower-dimensional coincidences prevent tangencies and pinches. The subdivision has linear size. Find its connected boundary components, called \Def{shell}{shells}, by edge traversal.

For completeness, an oriented \Use{shell}{shell} bounds a bounded side and an unbounded side by separation. The material is locally on one side throughout. A \Use{shell}{shell} with material on its bounded side is the outer boundary of exactly one material component. To see the bijection, order the bounded sides of disjoint \Use{shell}{shells} by inclusion. They are nested or disjoint. The region inside a \Use{shell}{shell} and outside its immediate children is connected, since a path entering a child can be rerouted just outside its connected boundary. Material alternates on descending this nesting order, starting with empty exterior. Thus each outer \Use{shell}{shell} identifies one \Use{atom}{atom}. The sign of oriented volume, computed by summing signed tetrahedron volumes, distinguishes outer from inner \Use{shell}{shells}. Every material patch on the \Use{voxel}{voxel} surface belongs to an outer \Use{shell}{shell}, because its outward side can escape the \Use{voxel}{voxel} without meeting the \Use{shell}{shell} again. Inner \Use{shell}{shells} therefore have no face incidences and need no assignment for the component graph. An inward point just off an outer face identifies its \Use{atom}{atom}, or one can store the indexed oriented face itself.

Across an open shared material patch, a small ball in $P^\circ$ joins its two incident \Use{atom}{atoms}. All steps have the stated bounds.
\end{proof}

\begin{lemma}\statement{l:glue}
For any list of $s$ distinct \Use{voxel}{voxels}, one can construct all candidates of all \Use{window}{windows} contained in their closed union, with both directions of the incidence lists, in $O(b^3ns\log(2+bns))$ operations.
\end{lemma}
\begin{proof}
Join \Use{atom}{atoms} across shared material patches as in \lem{clip}. Inside any open \Use{window}{window}, the components of its induced graph correspond precisely to the components of the open material. Indeed, a polygonal path in that material can be perturbed there to avoid grid edges and vertices and to cross grid planes transversely. Each crossing then uses a shared patch. Conversely every graph step lifts to a path. In particular no connection is made solely on the boundary of the \Use{window}{window}.

There are $O(ns)$ vertices and edges. Copy each vertex into the $(b+1)^3$ placements containing its \Use{voxel}{voxel}, and each edge into the placements common to its endpoints, testing the second \Use{voxel}{voxel} by index arithmetic. Also copy one record per \Use{voxel}{voxel} into each placement, even for empty ones. Sort by placement and discard groups with fewer than $(b+1)^3$ such records. Traverse each remaining graph. Use the least \Use{atom}{atom} in a fixed order as component identifier, ordering first by grid index and then by the least indexed patch of the outer \Use{shell}{shell} in a deterministic clipping. This order is reproducible from the \Use{voxel}{voxel} alone. Sorting and traversal fit the bound.
\end{proof}

\subsection{Local queries and listing the jobs}
Group the grid into \Use{batch}{unit blocks} of $b$ consecutive \Use{voxel}{voxels} per axis. Use the same origin as the grid. The three parities of the integer \Use{batch}{unit block} index give eight colors. Process colors lexicographically, scanning the \Use{atom}{atoms} within each \Use{batch}{unit block} in the order of \lem{glue}. On reaching an unmarked \Use{atom}{atom}, select every candidate containing it and mark all their \Use{atom}{atoms}. This is an order permitted by \lem{charge}.

\begin{lemma}\statement{l:delay}
The selected jobs incident to a given \Use{batch}{unit block} can be recovered in time $T$. The same time bound suffices between successive outputs when listing the entire solution.
\end{lemma}
\begin{proof}
Two \Use{atom}{atoms} in the same candidate have grid indices differing by at most $b$ in each coordinate. Their \Use{batch}{unit block} indices therefore differ by at most one. In particular, distinct \Use{batch}{unit blocks} of the same color cannot affect one another.

To find the jobs selected during one \Use{batch}{unit block} scan, we need only the selections of its neighbors of earlier colors, including diagonal neighbors. Recursing decreases the color strictly, so every dependency chain has at most seven steps. For all jobs incident to the queried \Use{batch}{unit block}, begin with it and all its neighbors. The recursive calls stay within index distance eight in maximum norm. One more layer contains every \Use{window}{window} needed by these calls. Build the lists of \lem{glue} on this neighborhood of at most $19^3 b^3$ \Use{voxel}{voxels}. Process just the recursively requested \Use{batch}{unit blocks}, in color order. By induction each sees exactly its global marks when its scan begins. Each selected list is marked once. The construction and scan take time $T$. Filtering by a specified \Use{voxel}{voxel} costs at most as much.

\topic{Listing the material}Stream the \Use{batch}{unit blocks} meeting $P^\circ$ in lexicographic order. The projection of $P^\circ$ onto the first axis is an open interval, so its unit slabs are consecutive. For a slab, intersect $P^\circ$ with the slab and project the components onto the second axis. Merge the resulting integer index intervals of columns met in positive width. For each such column repeat with the third axis to obtain the nonempty \Use{batch}{unit blocks}.

For either projection use \lem{clip} with the unconstrained directions capped by grid planes strictly beyond the input. Its proof uses only a rectangular box with transverse faces. Each open component projects to an open interval whose endpoints are extrema on the outer \Use{shell}{shell}. Thus computing and merging intervals takes $O(n\log(2+n))$ operations per slab or column. Every one visited gives an output \Use{batch}{unit block}, so the same bound holds between consecutive indices, including initialization and termination.

\topic{Listing each job once}At a visited \Use{batch}{unit block}, recover its incident selected jobs. Queue a job only at the lexicographically first \Use{batch}{unit block} containing one of its \Use{atom}{atoms}, found from its incidence list. A job meets at most $3^3=27$ \Use{batch}{unit blocks} this way, since its side is at most two. Every visited \Use{batch}{unit block} has an \Use{atom}{atom} and hence a covering job. After any $j$ visits at least $\lceil j/27\rceil$ distinct jobs have entered the queue. Release one after every 27 visits and drain the queue at the end. This gives the claimed worst-case \Use{delay}{delay}, including the first and last outputs.
\end{proof}

\begin{proofof}{\thm{fast}}
Compute the shift of \lem{shift}. Use \lem{delay} to implement \lem{charge}. Each optimal cube intersects at most eight \Use{batch}{unit blocks} in positive volume. Hence there are at most $8K$ visits. All queue operations fit the per-visit budget. This proves the total time bound. In fact, if $R$ jobs are returned, the same argument bounds the number of visits by $27R$, giving total time $O(T\min\{K,R\})$.

For local queries, store the input, shift and ordering rule. A query specifies a grid index and returns the selected cubes and component identifiers meeting the corresponding open \Use{voxel}{voxel} in positive volume. Queries require no stored queue or information from earlier queries. Computing the cardinality of the full solution still uses the enumeration bound.

For explicit boundaries, an inner \Use{shell}{shell} lies strictly inside its \Use{voxel}{voxel} and consists solely of input triangles. It must be a whole component of the original boundary, since otherwise it would have a cut edge on the \Use{voxel}{voxel} surface. There are at most $n$ such \Use{shell}{shells} over the entire grid. For each, locate its parent outer \Use{shell}{shell} by testing a representative against the outer \Use{shell}{shells} of that \Use{voxel}{voxel}, in $O(n)$ time total per inner \Use{shell}{shell}. No nested outer \Use{shell}{shell} can enclose that representative without an intervening inner \Use{shell}{shell} containing a separate material island. Such an island would be trapped in the \Use{voxel}{voxel}, contrary to connectedness of $P^\circ$. Equivalently one can select the smallest enclosing outer \Use{shell}{shell} by absolute volume. For each selected component, output its clipped material boundary, canceling paired patches on internal \Use{voxel}{voxel} faces. A given \Use{voxel}{voxel} occurs in only constantly many queried neighborhoods, so repeated scans respect the same total bounds.

Clipping uses a constant number of coordinates per constructed vertex. For word arithmetic one may classify \Use{shell}{shell} orientation at an extreme vertex by a local exterior ray, avoiding long rational volume sums. More explicitly, maximize a generic linear functional on a \Use{shell}{shell}, then take a ray from a nearby exterior point in the upper half-space to a nearby point in the relative interior of an incident facet, counting earlier transverse intersections with the \Use{shell}{shell}. Parity tells which side of that facet is unbounded. Only the incident star is needed after restricting to a sufficiently small symbolic neighborhood. The sum of star sizes over \Use{shell}{shells} is linear. The optional parent tests also use ray parity. The indices and shift of \lem{shift} use only constant-size arithmetic on the given words and $b$.
\end{proofof}

Together with \thm{gap}, the count factor has optimal order $\Theta(\eps^{-3})$ as $\eps$ tends to zero for general solids, assuming $\mathrm{P}\ne\mathrm{NP}$. The lower bound uses a fixed augmentation at a time.

%% file: sections/connected.tex
\clearpage
\section{Parameterized hardness for connected planar jobs}\label{sec:conn}
\backmap{conn}
\begin{theorem}\statement{t:conn}
Planar \SC is \Use{wh}{\Wone-hard} parameterized by the number $K$ of jobs, even for connected rational orthogonal polygons with holes allowed. The same holds for \Use{sp}{Small Partition}.
\end{theorem}

We adapt Marx's point-cover construction~\cite[Section~4, Figures~3--4]{marx}. We give the layout and offset argument explicitly. We use a row and a column for each clique position and test equality on the diagonal and adjacency elsewhere. The geometric issue is to turn point demands into positive-area material that a single connected job per block can reach.

\subsection{The discrete layout}
Let the graph have vertices $1,\ldots,m$, padding with isolated vertices so $m\ge4$, and let $k\ge2$ be the requested clique size. Put $h=1/(2m^2)$. The \Def{mesh}{mesh} is $h\Z^2$. For $z$ on it the \Def{tile}{demand tile} is $T(z)=z+[0,h]^2$. In an auxiliary point problem a square contains its west and south edges with the north and east endpoints excluded, precisely $[x,x+1)\times[y,y+1)$. A square covering \Use{mesh}{mesh} points can have each lower coordinate rounded up to the \Use{mesh}{mesh} without losing any of them. Such a rounded square covers a point $z$ exactly when its closure contains $T(z)$.

A \Def{block}{block} with integer address $v$ has nominal footprint $v+[0,1]^2$ and \Def{root}{root} $v+(1/2,1/2)$. Put five \Def{controls}{control points} in it, the \Use{root}{root} and the four points obtained by replacing one local coordinate of the \Use{root}{root} by $mh$ or $1-mh-h$. Set $K$ equal to the number of distinct \Use{block}{blocks}. A square assigned to a \Use{block}{block} has \Def{offsets}{offsets} $(i,j)$ if its lower corner is $v+h(i,j)$.

\begin{lemma}\statement{l:control}
In a cover of all \Use{controls}{control points} by at most $K$ mesh-aligned half-open squares there is exactly one square per \Use{root}{root}. Its \Use{offsets}{offsets} lie in $[-m,m]^2$ and it covers all five \Use{controls}{control points} of that \Use{block}{block}.
\end{lemma}
\begin{proof}
Distinct \Use{root}{roots} differ by at least one on some axis. Thus each gets its own square. A west \Use{controls}{control point} can only be covered from its own \Use{root}{root} or the immediately preceding \Use{root}{root} in the same row, by the distances to the other \Use{root}{roots}. Induct from left to right. At the start of a run the square must reach its own west point, giving horizontal \Use{offsets}{offset} at most $m$. A predecessor satisfying this bound ends at or before the west point of the next \Use{block}{block} and excludes its right endpoint. So each square covers its own west point. Induct from the opposite end for the east point. Its coordinate $1-mh-h$ forces \Use{offsets}{offset} at least $-m$ on the \Use{mesh}{mesh}, which excludes reaching the preceding east point. The vertical arguments are identical.
\end{proof}

A \Def{boundary}{boundary point} lies at the midpoint of an exposed nominal side, meaning the neighboring \Use{block}{block} across that side is absent. By \lem{control} only its own square can reach it. East or north forces the corresponding \Use{offsets}{offset} to be positive. West or south forces it to be nonpositive.

A \Def{wire}{wire} is an ordered path of \Use{block}{blocks} linked by the following point sets, called \Def{links}{connectors}. Along each directed axis use the signed \Use{offsets}{offset}, the dot product of $(i,j)$ with the axis direction. We describe the point sets by their \Use{tile}{tiles}. Under any reflection or interchange of axes, transform the closed \Use{tile}{tiles} and take their new southwest corners as points. This convention removes ambiguity about the open sides.

\begin{itemize}
\item For an eastward step put \Use{tile}{tile} starts $(jh,0)$ relative to the midpoint of the shared side, $-m\le j<m$. Use rotations for other straight steps.
\item At a right-angle bend omit the corner \Use{block}{block}. Link the preceding and following \Use{block}{blocks} by a diagonal step. In coordinates directed along the incoming and outgoing axes, put \Use{tile}{tiles} with starts $(jh,jh)$ at their common corner, $-m\le j<m$. Both other \Use{block}{blocks} at this corner must be absent.
\end{itemize}

\begin{lemma}\statement{l:wire}
The signed \Use{offsets}{offset} along a \Use{wire}{wire} cannot increase. At a diagonal step the outgoing signed \Use{offsets}{offset} is at most the incoming one. A constant signed value in $[-m,m]$ can be carried along the \Use{wire}{wire} by setting both signed coordinates at either end of each diagonal to that value. A horizontal and a vertical straight run can cross in one \Use{block}{block}.
\end{lemma}
\begin{proof}
By the \Use{offsets}{offset} bounds only the two endpoint squares can reach a \Use{links}{connector}. At a straight step with values $u,v$, the first covers all \Use{tile}{tiles} with $j<u$ and the second those with $j\ge v$. At a diagonal let $u_1,u_2$ and $v_1,v_2$ be the two directed \Use{offsets}{offsets} at the respective ends. The thresholds become $\min(u_1,u_2)$ and $\max(v_1,v_2)$. A gap is impossible, which proves the inequalities and the constant assignment. Straight crossings use independent coordinates.
\end{proof}

\topic{Closing the wires}For $i=1,\ldots,k$, put a clockwise rectangular loop of \Use{block}{blocks} with top row $y=40i$, bottom $y=-40i$ and sides $x=-40i,40k+40i$. Include all integral addresses on its perimeter except the four corners, replacing each corner by the diagonal just specified. On the last \Use{block}{block} of the top run add an east \Use{boundary}{boundary point}. For column $j$ use the transpose of a loop with top $40j$, bottom $-40j-20$, left $-40j-20$ and right $40k+40j+20$, transposing directions and the \Use{boundary}{boundary point} too. In particular the main column runs north. The loops within either family are nested. The different negative coordinates keep bends at least twenty \Use{block}{block} units from perpendicular crossings. Each loop has constant directed value by \lem{wire}. Write $p_i,q_j\in\{1,\ldots,m\}$ for these row and column values.

\subsection{Reading two values at a crossing}
At every intersection of a main row and column, use local addresses with the crossing at $(0,0)$. Put
\[
 t=(7,1),\quad z=(8,0),\quad u=(9,1),\qquad
 s=(1,7),\quad w=(0,8),\quad r=(1,9).
\]
The \Use{block}{blocks} $z,w$ already lie on the main \Use{wire}{wires}. Give the south neighbors of $t,u$ south \Use{boundary}{boundary points}, and the west neighbors of $s,r$ west \Use{boundary}{boundary points}. The \Def{readout}{row readout} consists of \Use{tile}{tile} starts $(jh,h)$, $0\le j\le m$, relative to the southeast corner of $t$. The \Def{shifted}{shifted diagonal} from $z$ to $u$ has starts $((j+1)h,jh)$, $-m\le j\le m$, relative to the northeast corner of $z$. Transpose both constructions for $s,w,r$.

Four \Def{tester}{tester blocks} are $a=(4,3)$, $b=(5,3)$, $c=(4,4)$, $d=(5,4)$. Use the following \Use{wire}{wires}, filling in every straight run and using ordinary diagonal \Use{links}{connectors} for steps changing both coordinates.
\[
\begin{array}{c@{\quad}l}
 t\to a & (7,1),(5,1),(4,2),(4,3)\\
 s\to c & (1,7),(1,5),(2,4),(4,4)\\
 u\to d & (9,1),(9,5),(8,6),(6,6),(5,5),(5,4)\\
 r\to b & (1,9),(6,9),(7,8),(7,4),(6,3),(5,3).
\end{array}
\]
The only internal crossing of these runs is $(7,6)$. At each ordinary diagonal the two other corner positions are vacant. The layout fits in the $10$-by-$10$ address range northeast of the crossing, disjoint from all other tests. See \figref{wires}.

\begin{lemma}\statement{l:read}
With row and column values $p,q$, the squares of $a,b,c,d$ have \Use{offsets}{offsets} satisfying
\[
             y_a\le-p,\qquad x_b\ge1-q,\qquad
             x_c\le-q,\qquad y_d\ge1-p .
\]
All four bounds can hold with equality simultaneously.
\end{lemma}
\begin{proof}
The \Use{readout}{readout} \Use{tile}{tile} at $j=p-1$ cannot be covered by $z$, which starts at horizontal displacement $p$. The \Use{block}{block} just below $t$ cannot extend north to the \Use{tile}{tile}, and the northeast \Use{block}{block} at the corner is absent. Thus $x_t\ge p$. Index zero is needed here when $p=1$. On the \Use{shifted}{shifted diagonal} use $j=p-1$ again. The \Use{tile}{tile} starts at horizontal displacement $p$ from the northeast corner of $z$, so $z$ misses it. The \Use{block}{block} below $u$ cannot extend above the seam. Only $u$ remains, forcing $y_u\le p-1$. Transposition gives $y_s\ge q$ and $x_r\le q-1$. Applying \lem{wire} along the four directed routes gives the displayed signs.

For attainment use \Use{offsets}{offsets} $(p,0),(p,m),(p,p-1)$ at $t,z,u$, and the transposed choices with $q$ at $s,w,r$. The \Use{readout}{row readout} splits at $j=p$ and the \Use{shifted}{shifted diagonal} at $j=p-1$, with the first \Use{block}{block} taking the strict prefix. Carry the signed values $-p,-q,p-1,q-1$ along the four listed \Use{wire}{wires}. At their last \Use{block}{blocks} the transverse coordinates are free. Take the following \Use{offsets}{offsets} in order $a,b,c,d$,
\[
             (0,-p),\quad (1-q,0),\quad (-q,-m),\quad(-m,1-p).
\]
These are compatible at every straight crossing and with all \Use{boundary}{boundary points}.
\end{proof}

\subsection{Testing a pair and connecting the material}
Move the common corner of the \Use{tester}{tester blocks} to the origin. Subdivide $R=[-mh,0]^2$ into \Use{tile}{tiles}
\[
     T_{\alpha\beta}=[-\beta h,(1-\beta)h]\times[-\alpha h,(1-\alpha)h],
     \qquad 1\le\alpha,\beta\le m.
\]
At crossing $(i,j)$ a pair $(\alpha,\beta)$ is \Def{allowed}{allowed} if $\alpha=\beta$ when $i=j$, and if the two vertices are adjacent when $i\ne j$. For every other pair add the southwest corner of $T_{\alpha\beta}$ as a point. Call the entire set of constructed points $X$.

\begin{lemma}\statement{l:test}
If $K$ half-open unit squares cover $X$, then the graph contains a $k$-clique. Conversely a clique yields the assignments of \lem{read}, whose four closed squares cover $R$ except for the open interior of $T_{pq}$ at each crossing.
\end{lemma}
\begin{proof}
Snap the squares to the \Use{mesh}{mesh}. Only the four \Use{tester}{tester blocks} can reach the small square $R$. By \lem{read}, $a$ misses the point $(-qh,-ph)$ at its top, $c$ at its right, $b$ at its left and $d$ at its bottom. Hence the selected pair must be \Use{allowed}{allowed}. The diagonal tests equate corresponding row and column values. All other tests enforce adjacency, which also excludes repetitions in a loopless graph.

Conversely assign the clique vertices in the same order to both families of loops. In $R$ the four closed squares from \lem{read} cut out, respectively, the strips
\[
       y\le-ph,\qquad x\ge(1-q)h,\qquad
       x\le-qh,\qquad y\ge(1-p)h.
\]
Their union misses just the stated open \Use{tile}{tile}. Its pair is \Use{allowed}{allowed}, so all required \Use{tile}{tiles} are covered.
\end{proof}

\begin{lemma}\statement{l:complex}
One can construct a connected union $F$ of closed \Use{mesh}{mesh} faces containing $T(z)$ for every $z\in X$, independently of any assignment. For a clique, $F$ is covered by $K$ connected subcomplexes, one in each assigned closed unit square.
\end{lemma}
\begin{proof}
Include each \Def{core}{block core} $v+[mh,1-mh]^2$, containing the five \Use{controls}{control tiles} and lying in every assigned square. Include each boundary \Use{tile}{tile} and join its southwest corner to its \Use{root}{root} by a horizontal then a vertical segment. A square containing both endpoints contains this path.

Include all \Use{links}{connector} \Use{tile}{tiles}. Attach their first and last \Use{tile}{tiles} to the corresponding \Use{root}{roots} by the same kind of paths. For an eastward \Use{links}{connector} use the first southwest and last southeast corners, at displacements $-mh$ and $mh$ on the midline. For a northeast \Use{links}{connector} use the first southwest and last northeast corners at $(-mh,-mh)$ and $(mh,mh)$. Transform these vertices with the closed \Use{tile}{tiles} for other directions. They lie in their respective endpoint squares for every admissible \Use{offsets}{offset}. Consecutive \Use{tile}{tiles} share at least a vertex. Each assigned prefix or suffix thus joins its own \Use{root}{root} path, and an empty portion leaves the path itself.

For the \Use{readout}{row readout} attach $(0,h)$ to $t$ and $((m+1)h,h)$ to $z$, relative to the \Use{readout}{readout} corner. For the \Use{shifted}{shifted diagonal} attach $((1-m)h,-mh)$ to $z$ and $((m+2)h,(m+1)h)$ to $u$ relative to the other corner. Substitution of the \Use{offsets}{offsets} in \lem{read} shows containment even at $p=1,m$, using $(2m+2)h<1$. Transpose for the column.

Inside $R$ keep the entire \Use{mesh}{mesh} skeleton and fill exactly the forbidden \Use{tile}{tiles}. Attach one fixed vertex on each of the bottom, right, left and top sides to the \Use{root}{roots} of $a,b,c,d$, respectively. Each such side belongs to the corresponding strip of \lem{test} even at zero strip width. The retained part of a strip is connected because its grid edges form a connected network and each filled cell meets that network. Assign it to its \Use{block}{block}. All paths lie along \Use{mesh}{mesh} edges and cannot fill any open \Use{allowed}{allowed} \Use{tile}{tile}. Each \Use{block}{block}'s assigned parts meet through its \Use{root}{root} and \Use{core}{core}. The full network is connected independently of the clique because the loops cross, the \Use{links}{connector} chains join their endpoints and every tester retains all its edges.
\end{proof}

\subsection{From a mesh complex to a polygon}
\begin{lemma}\statement{l:trim}
Let $r=h/(8K)$, $B=[-r,r]^2$, and $P=(F+B)/(1+2r)$. This is a connected orthogonal polygonal domain. A clique gives a connected $K$-job cover of $P$. Conversely, even $K$ closed unit squares covering $P$ imply a clique.
\end{lemma}
\begin{proof}
The sum thickens every elementary face to a rectangle. Incident faces gain interior overlap, and disjoint faces stay apart because $2r<h$. Opposite vertical sides of expanded rectangles have coordinates $ih-r$ and $jh+r$, which cannot coincide. The same holds horizontally. Thus there is no diagonal point pinch at a boundary vertex. This argument works also for each connected assigned subcomplex of \lem{complex}. Expansion distributes over union and increases every span by at most $2r$. Scaling gives the forward implication.

Undo the scaling of any square cover. For a square with lower corner $(x,y)$ the excess right interval is $[x+1,x+1+2r]$. Modulo $h$, the union of all these intervals has measure at most $2Kr<h$. Choose $\xi\in(0,h)$ outside it and choose $\zeta$ independently avoiding all excess top intervals. Every $z+(\xi,\zeta)$ for $z\in X$ belongs to $F$. Whichever enlarged square covers it still covers it after trimming to the half-open unit square at the same corner. Translate all trimmed squares by $-(\xi,\zeta)$ and apply \lem{test}.
\end{proof}

\begin{proofof}{\thm{conn}}
The \Use{block}{block} layout has $O(k^2)$ addresses, independent of $m$. All \Use{mesh}{mesh} faces, paths and thickened boundaries are constructible in $f(k)\poly(m)$ time since $1/h=2m^2$. The parameter is exactly the number of \Use{block}{blocks}. Apply \lem{trim} and the parameterized hardness of \Use{clique}{Clique}~\cite{df}. The planar optimum equality~\cite[Theorem~10]{aamand} transfers the result to partitions.
\end{proofof}

%% file: sections/disco.tex
\Needspace{13\baselineskip}
\section{Parameterized hardness with disconnected jobs}\label{sec:disco}
\backmap{disco}
\begin{theorem}\statement{t:disco}
Planar \DS and \Use{dp}{Disco-Small Partition} are \Use{wh}{\Wone-hard} in the number $K$ of jobs, even for simple rational orthogonal polygons.
\end{theorem}

The reverse implication of \lem{trim} is already stated for unrestricted squares. To obtain a \Use{simple}{simple polygon} we prove a transformation that preserves the entire optimum, independently of any budget.

\subsection{Opening the holes}
Let $P$ be a rational orthogonal polygonal domain with $m$ holes. Choose a common positive denominator $D$ of its vertex $x$-coordinates and put $h=1/D$. A \Def{column}{mesh column} is the open vertical strip $jh<x<(j+1)h$. Within it the vertical section of $P$ is independent of $x$. If $m=0$ keep $P$ unchanged.

For hole $i$, $1\le i\le m$, take a horizontal edge at its greatest height. Write $a_i$ for the left endpoint's first coordinate. Shoot a vertical segment upward from this edge at
\[
       x_i=a_i+\frac{ih}{4(m+1)}
       \qquad\text{and set}\qquad
       w=\frac{h}{16(m+1)}.
\]
Stop at the first boundary strictly above the starting point. The \Def{channel}{channel} is the rectangle extending this segment by $w$ horizontally on each side. Remove all closed \Use{channel}{channels} and take the closure of the remaining interior, obtaining $P'$.

\begin{lemma}\statement{l:cut}
The polygon $P'\subseteq P$ is simple and orthogonal, with at most four new corners per hole. For every $s\in(h/2,h)$, all lines $x=jh+s$ have identical sections in $P$ and $P'$.
\end{lemma}
\begin{proof}
The \Use{channel}{channels} lie in the first quarter of their respective \Use{column}{columns}. Their horizontal intervals are disjoint even modulo $h$, and the lower and upper ends lie in horizontal edge interiors throughout their widths. A \Use{channel}{channel} hitting another hole reaches one whose greatest height is strictly larger. Thus the directed links between holes and the exterior form a tree rooted at the exterior. Cutting one \Use{channel}{channel} between distinct boundary cycles merges the cycles, preserving connectedness. Indeed one may follow the first boundary to the cut, traverse one bank, follow the second boundary and return along the other bank. The result is a single simple cycle replacing the two. Contracting any subset of tree edges leaves each remaining edge between distinct vertices, so this works in every order. Each cut produces four corners, and the asserted lines avoid all cuts.
\end{proof}

\begin{lemma}\statement{l:restore}
Every finite closed unit-square cover of $P'$ can be converted into one of $P$ of the same cardinality. In particular $\OPT_1^{\rm D}(P')=\OPT_1^{\rm D}(P)$.
\end{lemma}
\begin{proof}
Choose $s\in(h/2,h)$ avoiding the residues of all vertical square sides modulo $h$. For each square $[u,u+1]\times[v,v+1]$ put $b=\lceil(u-s)/h\rceil$. Its sample lines $x=jh+s$ have indices $b,\ldots,b+D-1$. Replace it by
\[
                        [bh,(b+D)h]\times[v,v+1].
\]
The replacement spans all corresponding \Use{column}{columns}. A point of $P^\circ$ in such a \Use{column}{column} has a same-height sample in $P'$ by \lem{cut}. The square covering that sample now covers the point after replacement. Taking closures handles \Use{column}{column} boundaries. The opposite inequality follows from $P'\subseteq P$.
\end{proof}

\begin{proofof}{\thm{disco}}
Start with the polygon from \lem{trim}. Its forward cover supplies $K$ squares, and its converse uses only squares. Apply \lem{restore} without changing $K$. The product of all input denominators is an admissible $D$ of polynomial bit length. Scanning edges finds the cuts in polynomial time without enumerating the \Use{column}{columns}. Assigning interior cells to covering squares proves the partition version as in \secref{overview}.
\end{proofof}

\begin{corollary}\statement{cor:eptas}
Unless $\mathrm{FPT}=\mathrm{W}[1]$, neither planar problem admits a single criterion \Use{eptas}{EPTAS}.
\end{corollary}
\begin{proof}
Use the standard approach: run the EPTAS with count tolerance $1/(2K)$ for $K\ge1$. On a yes-instance its integer count is at most $K+1/2$, hence at most $K$.
\end{proof}

\topic{Why connectivity matters}In the frame $[0,2]\times[0,1]$ with the interior of $[0.4,1.6]\times[0.3,0.7]$ deleted, the two unit halves are connected. For $h=1/5$ the \Use{channel}{channel} has center $17/40$ and half-width $1/160$. After the cut, two squares must still project onto $[0,1]$ and $[1,2]$ to cover the bottom edge, and the outer corners force both vertical intervals to be $[0,1]$. Inside the left square the upper strip to the right of the cut has become separated from the left corners. Two connected jobs fail and three suffice. This explains the simple-polygon restriction in \thm{disco} and the wider domain class in \thm{conn}.

%% file: sections/schemes.tex
\Needspace{13\baselineskip}
\section{Planar bicriteria approximation schemes}\label{sec:scheme}
\backmap{scheme}
\begin{theorem}\statement{t:scheme}
For rational planar polygonal domains, with holes allowed, both \DS and \SC admit deterministic $(1+\eta,1+\delta)$ \Use{eptas}{EPTASes} for $0<\eta,\delta\le1$. They return a count and a succinct cover in $f(1/\eta,1/\delta)L^{O(1)}$ bit time, expandable in additional output-polynomial time. For \DS one can take
\[
                       f=2^{O(1/(\eta\delta^2))}.
\]
\end{theorem}

We first give a direct algorithm for disconnected jobs. In addition to exhaustive search in a bounded square, we give a faster algorithm processing one row at a time. We then show how to use the same subdivision when connectedness is required.

\subsection{A finite local problem}
Put $q=\lceil1/\delta\rceil$, $h=1/q$, $a=1+h$, and $M=\lceil8/\eta\rceil$. A \Def{snapped}{snapped square} has side $a$ and lower corner in $h\Z^2$. For each shift $\sigma\in\{0,\ldots,M-1\}^2$, subdivide the plane into open squares of side $M$, called \Def{district}{coarse tiles}, with lower corners in $\sigma+M\Z^2$. Only demands in a \Use{district}{tile}'s interior are imposed there. Candidate squares may extend across its boundary. For \DS use each \Use{snapped}{snapped square} meeting the open \Use{district}{tile} in positive area. For \SC use all its \cpieces, computed in the entire square.

\begin{lemma}\statement{l:snap}
A local instance has $O(M^2 q^2)$ placements. It has a finite set of \Def{witness}{witnesses}, each incident to at most $d=(q+1)^2$ candidates. Covering them suffices to cover the closure of the interior demands. The optimal unit-side jobs meeting the \Use{district}{tile} in their interiors can be rounded to a feasible local solution without increasing their number.
\end{lemma}
\begin{proof}
Overlay the polygon edges, \Use{district}{tile} boundary and the lines of the $h$-grid within and just outside the \Use{district}{tile}, including all candidate squares. Take one point in each open two-dimensional face inside the \Use{district}{tile} and $P^\circ$. Incidence is constant throughout such a face. Only $q+1$ starts per axis can contain an off-grid point, with a unique component for each placement that contains it. Use the same density and closure argument as in \lem{local}. Rounding a unit square's lower corner down to the grid gives a containing square of side $a$. A connected job completes within that square. For a fixed optimal family its interior points cover a dense subset of the interior demand, since its boundaries have empty interior. The rounded closed candidates therefore cover all \Use{witness}{witnesses}. The number of placements follows by counting starts within distance $a$ of the \Use{district}{tile}.
\end{proof}

\begin{lemma}\statement{l:dp}
For \DS the exact local minimum can be computed in $2^{O(Mq^2)} L^{O(1)}$ bit time at an integral \Use{district}{tile} origin of polynomial bit length.
\end{lemma}
\begin{proof}
Trying all subsets already gives $2^{O(M^2q^2)}$ times a polynomial. For the improvement, mark an elementary open grid square if it contains a \Use{witness}{witness}. Every \Use{snapped}{snapped square} contains such a grid square entirely or misses it, so a single bit per grid square suffices.

Sweep upward one grid row at a time. In the first row initialize all subsets of placements spanning it and pay their cardinalities, rejecting those that miss a marked square in the row. At each next row discard placements that expire and choose a subset of the placements starting there. Charge only the new choices. Require that the retained and new placements cover every mark of the row. For each resulting subset store the minimum cumulative charge and a predecessor. A discarded square cannot affect a future row. Conversely every local solution gives this sequence of subsets, charging each selected square once. Induction on rows proves optimality.

Each row is spanned by $q+1$ possible vertical starts and $O(Mq)$ horizontal starts. This bounds the number of active placements by $O(Mq^2)$ and the number of subset transitions per row by $2^{O(Mq^2)}$. There are $Mq$ rows. The marking tests use rational segment clipping or a planar arrangement of polynomial size in $L,M,q$.
\end{proof}

\subsection{When one placement has many components}
For connected jobs the number of components per placement can depend on $n$. We use a different finite solver. Let $V$ be the candidate family and $E_x$ the candidates containing \Use{witness}{witness} $x$. The \Def{co}{co-occurrence graph} $G$ on $V$ joins distinct vertices in a common $E_x$. A \Def{support}{planar support} on $U\subseteq V$ is a planar graph with vertex set $U$ in which every nonempty $E_x\cap U$ induces a connected subgraph.

\begin{lemma}\statement{l:support}
Every subfamily has a \Use{support}{planar support}. For $0<\gamma\le1$, any feasible local family of size greater than $(1+\gamma)$ times the local minimum has a strictly improving exchange deleting at most $\lceil C/\gamma^2\rceil$ of its members and inserting fewer others, for an absolute $C$.
\end{lemma}
\begin{proof}
Consider, for analysis only, the finite family of all complete components of all \Use{snapped}{snapped squares} meeting $P^\circ$. It covers $P$. Scale by $1/a$ and apply the representation theorem of Aamand et al.~\cite[Lemma~3]{aamand}. For one representative of each open overlay face, membership is preserved in a family of properly non-piercing simply connected regions. Here each pair has connected differences and its boundaries meet only at finitely many proper crossings. Every local \Use{witness}{witness} has the incidence pattern of one of these representatives restricted to the local candidates, since it avoids polygon and grid boundaries. Repeated patterns can use the same representative. Coincident candidates can first be identified locally and globally, keeping a local realization whenever available.

Restrict the representation to any subfamily. The support theorem of Raman and Ray~\cite{raman} gives the first claim. For the second apply the discrete exchange theorem recorded in~\cite[Lemma~1]{aamand} to the two local covers of the representative points. The inserted candidates come from the compared optimum. Canceling common entries yields a genuine improving exchange. No modified region is needed by the algorithm.
\end{proof}

A \Def{minor}{depth-$r$ minor} is obtained by contracting pairwise disjoint connected vertex sets of radius at most $r$ measured internally, and deleting unwanted vertices and edges. These contracted sets are the \Def{branch}{branch sets}. We count only simple edges. A class has \Def{expansion}{bounded expansion} if for each $r$ the edge-to-vertex ratio of every such minor is bounded by a function of $r$ alone.

\begin{lemma}\statement{l:density}
For any system of rank at most $d$ (that is, $|E_x|\le d$) with the support property of \lem{support}, each \Use{minor}{depth-$r$ minor} $J$ of its \Use{co}{co-occurrence graph} satisfies
\[
                    |E(J)|\le 3\mathrm e\big((2r+1)d+1\big)|V(J)|.
\]
\end{lemma}
\begin{proof}
Fix a center in each \Use{branch}{branch set}. For each minor edge $ij$, choose a path of length at most $2r+1$ between the centers inside the two sets, and fix a witnessing $E_x$ for every step. At most $b=(2r+1)d$ other \Use{branch}{branch sets} meet these \Use{witness}{witnesses}. Retain \Use{branch}{branch sets} independently with probability $p=1/(b+1)$. Call the edge good if its two sets survive and all the other sets just listed disappear. The probability is at least $p^2(1-p)^b\ge p^2/\mathrm e$.

Take a \Use{support}{planar support} on the union of retained sets. Each step of a good edge's path can be routed in the support using only its two sets, by connectedness of the corresponding restricted \Use{witness}{witness}. Concatenating and removing cycles gives a simple route between the centers. Routes for independent good edges are vertex-disjoint. They avoid every nonincident center. Perturb the finitely many routes in small neighborhoods so that shared segments separate and independent routes stay disjoint. The strong Hanani--Tutte theorem~\cite{ht} implies that the graph of good edges is planar. This step allows the route to alternate between its two sets, which need not be internally connected in the support.

For $Z$ retained \Use{branch}{branch sets} there are at most $3Z$ good edges. Taking expectations gives $p^2|E(J)|/\mathrm e\le3p|V(J)|$.
\end{proof}

\begin{lemma}\statement{l:fo}
A local connected solution within factor $1+\gamma$ of the local optimum can be constructed deterministically in $g(q,1/\gamma,M)L^{O(1)}$ bit time.
\end{lemma}
\begin{proof}
Build the local overlay and incidence lists by clipping. At each placement the number of components is polynomial in $n$. Store a unary predicate $A$ for selection and, for $1\le j\le d$, a relation $R_j$ listing one tuple in arbitrary order for each size-$j$ \Use{witness}{witness} set. The graph joining entries that co-occur in a tuple, the \Def{gaifman}{Gaifman graph}, is exactly $G$. By \lem{density} its class has effectively \Use{expansion}{bounded expansion} for fixed $q$.

Start with all candidates selected. For $1\le s\le\lceil C/\gamma^2\rceil$ and $0\le t<s$, existentially choose distinct selected elements $z_1,\ldots,z_s$ and distinct unselected elements $w_1,\ldots,w_t$. Let $B(v)$ abbreviate
\[
        \bigvee_{i=1}^t v=w_i\quad\lor\quad
           \left(A(v)\land\bigwedge_{i=1}^s v\ne z_i\right).
\]
The feasibility test is the conjunction over $j$ of the first-order sentences with these free choices
\[
 \forall v_1\cdots v_j\quad
 \left(R_j(v_1,\ldots,v_j)\ \Longrightarrow\ \bigvee_{\ell=1}^j B(v_\ell)\right).
\]
The first-order model-checking algorithm of Dvo\v r\'ak, Kr\'al' and Thomas~\cite{dkt} for relational structures of \Use{expansion}{bounded expansion} applies. Its construction uses computable bounds on shallow-minor densities, given explicitly here, and the sentence and vocabulary sizes depend only on $q,1/\gamma$. Recover the choices by pinning one variable at a time with unary singleton predicates and trying elements. This costs polynomially many decision calls and leaves the graph unchanged. Each exchange decreases the size, giving at most $|V|$ iterations. On termination \lem{support} supplies the ratio.
\end{proof}

\subsection{Shifts and binary coordinates}
\begin{lemma}\statement{l:average}
For either problem, solving each \Use{district}{tile} within factor $1+\eta/4$ and choosing the cheapest shift yields at most $(1+\eta)$ times the unit optimum, counting repetitions.
\end{lemma}
\begin{proof}
Use the shifting argument of Hochbaum and Maass~\cite{hm}. Of the $M$ horizontal shifts at most one puts a vertical grid line strictly inside a given unit interval. Thus the expected number of \Use{district}{tile} columns that an optimal square meets in positive width is at most $1+1/M$. Shift independently in the other direction. By \lem{snap}, summing local benchmarks charges each original job at most the number of \Use{district}{tiles} its square meets in positive area. The least shift costs at most the average, whose factor is
\[
                  (1+\eta/4)(1+1/M)^2\le1+\eta
                  \qquad (0<\eta\le1).
\]
Closed outputs cover the \Use{district}{tile} boundaries by density. The argument restricts only demands to \Use{district}{tile} interiors.
\end{proof}

\begin{lemma}\statement{l:reuse}
For each shift, we can compute the cost and a succinct description of all local solutions using $(n+Mq)^{O(1)}$ representative instances, with polynomial additional bit work per instance in $L,M,q$ and the local representation size.
\end{lemma}
\begin{proof}
Translate the entire local grid template continuously by a variable lower corner $u\in\R^2$. Include the supporting lines of the input edges, coordinate lines through their endpoints, and all template lines up to distance $a$ outside the \Use{district}{tile}. Add a fixed enclosing frame. The normals are fixed and the offsets are affine in $u$. Apply the two-coordinate version of \lem{event}. In the translation plane, the resulting polynomially many lines partition a padded bounding rectangle of relevant origins into polynomially many relatively open faces of all dimensions. Within a face, each translated grid square, the clipped components and the \Use{witness}{witness} memberships correspond via their \Use{label}{sign labels}. The local data need only be built once per face at a rational representative. For that representative translate the template with it, even if it is off the original grid.

Store selected offsets relative to $u$ and, when needed, a label of a contained open face for each selected component. Transport these choices to every actual origin in the face. To price the record substitute $u=\sigma+Mz$ and count the integral $z$ in the face. Clear denominators and convert strict integral inequalities to weak ones with a unit gap. Use~\cite{barvinok} in dimension two. Multiply by the local count and sum, including zero- and one-dimensional faces. All coefficients and counts have polynomial bit length. Empty records cost nothing. The shift, face descriptions and records describe a cover, and a specified \Use{district}{tile} can be reconstructed by instantiating its template. For explicit output enumerate contributing origins by coordinate bisection with the same counts, skipping empty records.
\end{proof}

\Needspace{6\baselineskip}
\begin{proofof}{\thm{scheme}}
Use \lem{dp} or \lem{fo} with $\gamma=\eta/4$, and combine \lem{average} and \lem{reuse}. The $M^2$ shifts and polynomial factors in $M,q$ are absorbed in the parameter dependence. For disconnected jobs $Mq^2=O(1/(\eta\delta^2))$. On polynomial-diameter inputs all nonempty \Use{district}{tiles} can also be listed directly. The allowed increase in side length is what makes the number of grid starts per \Use{witness}{witness} independent of the input precision.
\end{proofof}

\subsection{Why the support argument is planar}
Rounding controls how many candidates can cover an interior point in either dimension. In the plane the support theorem also limits how these choices can interact. The construction in \secref{gap} gives a direct obstruction to this second property in space.

Use two different interval triples for the two classes of the complete bipartite graph $K_{s,s}$, $s\ge2$. The geometric arguments of \lem{star} and \lem{aux} use only the separation of the classes, so they apply with these two classes alone. For each vertex, call the job containing its incident paths and their stems its \Def{vstar}{vertex star}, as constructed in \lem{aux}. Form one cover of the \Use{demand}{local demand} from the left \Use{vstar}{vertex stars} and another from the right ones. Each edge \Use{tip}{tip} belongs to exactly its two endpoint \Use{vstar}{stars}. Even if each \Use{vstar}{star} is extended to any connected job of side $1+\eps$, it cannot gain another \Use{tip}{tip}. Indeed, its original incident edges have a unique common endpoint. By \lem{star} every new edge would have to share that endpoint too.

\begin{plate}
\input{figs/support}
\fcap{support}{On the left, rows and columns encode membership in the two families of jobs. They show incidences only. The red tip lies in $L_2$ and $R_3$, so every support must contain the red edge on the right.}
\end{plate}

Consequently every graph connecting the jobs at each \Use{tip}{tip} must include all $s^2$ edges between the two families. These demands have frequency two, yet the support already has unbounded edge density before any contraction. This explains why the frequency bound alone suffices for \thm{fast} but cannot justify the sparse-graph step in \thm{scheme}.

%% file: figs/support.tex
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
\foreach \i in {1,2,3}{
  \filldraw[draw=lake,fill=lake!10,rounded corners=2pt] (.42,1.06*\i-.32) rectangle(4.18,1.06*\i+.32);
  \node[lbl,anchor=east]at(.39,1.06*\i) {$L_{\i}$};
  \draw[sand,line width=1.15pt,rounded corners=2pt] (1.22*\i-.34,.49) rectangle (1.22*\i+.34,3.74);
  \node[lbl]at(1.22*\i,4.05){$R_{\i}$};
}
\foreach \i in {1,2,3}{\foreach \j in {1,2,3}{\fill[ink](1.22*\j,1.06*\i)circle(2.1pt);}}
\fill[ruby](3.66,2.12)circle(3.3pt);
\node[lbl]at(2.23,-.02){Nine tips, each in two jobs};
\end{scope}
\draw[arr] (5.02,2.1)--node[above,lbl]{forces}(6.75,2.1);
\begin{scope}[shift={(8,0)}]
\foreach \i in {1,2,3}{\foreach \j in {1,2,3}{\draw[slate!72] (0,{1.45*\i-.73})--(4.2,{1.45*\j-.73});}}
\draw[ruby,very thick](0,2.17)--(4.2,3.62);
\foreach \i in {1,2,3}{
\node[circle,fill=mist,draw=lake,inner sep=2.3pt,font=\small]at(0,1.45*\i-.73){$L_{\i}$};
\node[circle,fill=sand!15,draw=sand,inner sep=2.3pt,font=\small]at(4.2,1.45*\i-.73){$R_{\i}$};}
\node[lbl]at(2.1,-.02){Every left--right pair must be adjacent};
\end{scope}
\end{tikzpicture}

%% file: sections/conclusion.tex
\section{Future Directions}

The LLM-generated results above beg some interesting open questions and new directions beyond those discussed and prompted for improvement. The first natural question is whether the techniques here can be extended to other notions of \emph{small}. The primary direction of interest would be allowing rotation of the axis-aligned cube, since this is a natural relaxation of the constraints that still maintains the spirit of promoting efficient assembly time. Several other interesting notions of small are addressed in Abrahamsen and Rasmussen~\cite{Abrahamsen2025Partitioning}.

Another issue that appears in several of our results is output sensitivity. For this writeup, we devoted our focus to algorithms that are efficient in the bounded diameter setting. However, when the polygon has large diameter, there is a stark difference between the state of the art in 2D and 3D. In 2D, the techniques of Aamand, Abrahamsen, Browne, Goswami, Kasthurirangan, Kleist, Mitchell, Polishchuk, and Stade \cite{aamand} are easy to adapt for the 2D bicriteria algorithms described here and more generally for efficient 2D approximations algorithms. However, the techniques do not translate as easily to the 3D case, since a fundamental idea used is a tradeoff between the accuracy needed to efficiently cover regions far from vertices and the area of those regions. When the area becomes large, rudimentary estimations suffice, and more involved techniques are only needed for ``skinny corridors''. This tradeoff is more complicated in 3D, since a region can be wide and nearly flat, which means low-volume areas far from vertices can require many pieces to cover it, and the locations of those pieces need to be specifically calibrated.

%% file: bib.bib
@misc{aamand,
 author={Anders Aamand and Mikkel Abrahamsen and Reilly Browne and Mayank Goswami and Prahlad Narasimhan Kasthurirangan and Linda Kleist and Joseph S. B. Mitchell and Valentin Polishchuk and Jack Stade},
 title={Covering and Partitioning Complex Objects with Small Pieces},
 year={2026},
 howpublished={\href{https://arxiv.org/abs/2603.23216}{arXiv:2603.23216}},
 note={Version 1}}

@misc{practical,
 author={Mikkel Abrahamsen and Reilly Browne and Mayank Goswami and Prahlad Narasimhan Kasthurirangan and Joseph S. B. Mitchell and Michael Perk and Valentin Polishchuk},
 title={Practical Algorithms for Decomposing Objects into Small Components},
 year={2026},howpublished={\href{https://rajalo.github.io/papers/Fast_Covers_with_Small_Pieces\%20(1).pdf}{Manuscript}}}

@article{barvinok,
 author={Alexander I. Barvinok},
 title={A polynomial time algorithm for counting integral points in polyhedra when the dimension is fixed},
 journal={Mathematics of Operations Research},volume={19},number={4},pages={769--779},
 year={1994},note={\href{https://doi.org/10.1287/moor.19.4.769}{doi:10.1287/moor.19.4.769}}}

@article{bg,
 author={Herv{\'e} Br{\"o}nnimann and Michael T. Goodrich},
 title={Almost optimal set covers in finite {VC}-dimension},
 journal={Discrete \& Computational Geometry},volume={14},pages={463--479},year={1995},
 note={\href{https://doi.org/10.1007/BF02570718}{doi:10.1007/BF02570718}}}

@misc{saket,
 author={Sushant Sachdeva and Rishi Saket},
 title={Nearly Optimal {NP}-Hardness of Vertex Cover on $k$-Uniform $k$-Partite Hypergraphs},
 year={2011},howpublished={\href{https://arxiv.org/abs/1105.4175}{arXiv:1105.4175}}}

@inproceedings{marx,
 author={D{\'a}niel Marx},
 title={Efficient approximation schemes for geometric problems?},
 booktitle={Algorithms -- ESA 2005},
 series={Lecture Notes in Computer Science},volume={3669},pages={448--459},publisher={Springer},year={2005},
 note={\href{https://doi.org/10.1007/11561071_41}{Published version}}}

@book{df,
 author={Rod G. Downey and Michael R. Fellows},
 title={Parameterized Complexity},publisher={Springer},year={1999}}

@inproceedings{raman,
 author={Rajiv Raman and Saurabh Ray},
 title={Planar support for non-piercing regions and applications},
 booktitle={26th Annual European Symposium on Algorithms (ESA 2018)},
 series={LIPIcs},volume={112},pages={69:1--69:14},year={2018},
 note={\href{https://doi.org/10.4230/LIPIcs.ESA.2018.69}{doi:10.4230/LIPIcs.ESA.2018.69}}}

@article{dkt,
 author={Zden{\v e}k Dvo{\v r}{\'a}k and Daniel Kr{\'a}l' and Robin Thomas},
 title={Testing first-order properties for subclasses of sparse graphs},
 journal={Journal of the ACM},volume={60},number={5},pages={36:1--36:24},year={2013},
 note={\href{https://arxiv.org/abs/1109.5036}{arXiv:1109.5036}}}

@article{ht,
 author={Radoslav Fulek and Jan Kyn{\v c}l and D{\"o}m{\"o}t{\"o}r P{\'a}lv{\"o}lgyi},
 title={Unified {Hanani--Tutte} theorem},
 journal={Electronic Journal of Combinatorics},volume={24},number={3},pages={P3.18},
 year={2017},note={\href{https://doi.org/10.37236/6663}{doi:10.37236/6663}}}

@article{hm,
 author={Dorit S. Hochbaum and Wolfgang Maass},
 title={Approximation schemes for covering and packing problems in image processing and {VLSI}},
 journal={Journal of the ACM},volume={32},number={1},pages={130--136},year={1985}}

@article{Luo2012Chopper,
  author    = {Luo, Linjie and Baran, Ilya and Rusinkiewicz, Szymon and Matusik, Wojciech},
  title     = {Chopper: Partitioning models into {3D}-printable parts},
  journal   = {ACM Transactions on Graphics},
  volume    = {31},
  number    = {6},
  pages     = {129:1--129:9},
  year      = {2012},
  doi       = {10.1145/2366145.2366148}
}

@inproceedings{Chen2022Skeleton,
  author    = {Chen, Xun and Chen, Mingyong},
  title     = {Skeleton partition models for {3D} printing},
  booktitle = {Second International Conference on Medical Imaging and Additive Manufacturing (ICMIAM 2022)},
  volume    = {12179},
  pages     = {1217912},
  year      = {2022},
  doi       = {10.1117/12.2636369}
}

@article{Jiang2017Models,
  author    = {Jiang, Xiaotong and Cheng, Xiaosheng and Peng, Qingjin and Liang, Luming and Dai, Ning and Wei, Mingqiang and Cheng, Cheng},
  title     = {Models partition for {3D} printing objects using skeleton},
  journal   = {Rapid Prototyping Journal},
  volume    = {23},
  number    = {1},
  pages     = {54--64},
  year      = {2017},
  doi       = {10.1108/RPJ-07-2015-0091}
}

@article{Ko2025DECOmposer,
  author    = {Ko, Minseok and Yoon, Yeongjun and Kim, Jaeyeon and Kim, Samyeon and Kwon, Soonjo},
  title     = {{D-ECOmposer}: Sustainable part decomposition for additive manufacturing using machine learning based life cycle assessment},
  journal   = {Additive Manufacturing},
  volume    = {103},
  pages     = {104759},
  year      = {2025},
  doi       = {10.1016/j.addma.2025.104759}
}

@article{Yao2024Comparative,
  author    = {Yao, Yuan and Cheng, Longyu and Li, Zhengyu},
  title     = {A comparative review of multi-axis {3D} printing},
  journal   = {Journal of Manufacturing Processes},
  volume    = {120},
  pages     = {1002--1022},
  year      = {2024},
  doi       = {10.1016/j.jmapro.2024.04.084}
}

@article{Vanek2014Packmerger,
  author    = {Vanek, Juraj and Garcia Galicia, Jorge A. and Benes, Bedrich and Mech, Radom{\'\i}r and Carr, Nathan A. and Stava, Ondrej and Miller, Gavin S. P.},
  title     = {Packmerger: A {3D} print volume optimizer},
  journal   = {Computer Graphics Forum},
  volume    = {33},
  number    = {6},
  pages     = {322--332},
  year      = {2014},
  doi       = {10.1111/cgf.12353}
}

@inproceedings{Abrahamsen2025Partitioning,
  author    = {Abrahamsen, Mikkel and Rasmussen, Nichlas Langhoff},
  title     = {Partitioning a polygon into small pieces},
  booktitle = {Proceedings of the 2025 Annual ACM-SIAM Symposium on Discrete Algorithms (SODA)},
  pages     = {3562--3589},
  year      = {2025},
  publisher = {SIAM},
  doi       = {10.1137/1.9781611978322.118}
}

@inproceedings{browne2026dominating,
  author    = {Browne, Reilly and Chang, Hsien-Chih},
  title     = {Single-Criteria Metric $r$-Dominating Set...},
  booktitle = {SoCG 2026 (LIPIcs Vol. 367)},
  pages     = {24:1--24:17},
  year      = {2026}
}

@inproceedings{abrahamsen2026practical,
  author    = {Abrahamsen, Mikkel and Browne, Reilly and Goswami, Mayank and Kasthurirangan, Prahlad Narasimhan and Mitchell, Joseph and Perk, Michael and Polishchuk, Valentin},
  title     = {Practical Algorithms for Decomposing Objects into Small Components},
  booktitle = {Proceedings of the 15th Computational Geometry: Young Researchers Forum (CG:YRF)},
  year      = {2026},
  address   = {New Brunswick, NJ, USA}
}

@inproceedings{filtser2022low,
  author    = {Filtser, Arnold and Le, Hung},
  title     = {Low Treewidth Embeddings of Planar and Minor-Free Metrics},
  booktitle = {2022 IEEE 63rd Annual Symposium on Foundations of Computer Science (FOCS)},
  pages     = {1081--1092},
  year      = {2022},
  publisher = {IEEE},
  doi       = {10.1109/FOCS54457.2022.00105}
}
